\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.08in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{microtype,enumitem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Speed on Bernoulli percolation clusters of linear and virtually nilpotent-by-abelian groups}}
\title{Speed on Bernoulli percolation clusters of linear and virtually nilpotent-by-abelian groups}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the bond versions of the two speed conjectures of Benjamini, Lyons and Schramm for finitely generated linear groups over arbitrary fields and for groups with a finite-index nilpotent-by-abelian subgroup. In the zero-speed case the conclusion extends to every left-invariant law of edge configurations. In the positive-speed case we use a local probability estimate for abelian projections on the infinite cluster. Two-sided walk records allow sparse changes in a path without assuming independence of its increments. A bound on the largest fiber of the resulting sum converts conditional entropy of these changes to linear endpoint entropy.
\end{abstract}

\section{Statement and strategy}
Let $\Gamma$ be an infinite finitely generated group. For a finite symmetric generating set $S$ excluding the identity $e$, let $G$ be the undirected Cayley graph with edges $\{x,xs\}$, $s\in S$. In Bernoulli bond percolation each edge is independently open with probability $p$. All vertices remain. For a cluster $C$ and a simple random walk started at $o\in C$, speed means the almost sure limit of $d_C(o,X_n)/n$ in the intrinsic graph distance. An isolated vertex always stays put. We write $|\cdot|$ for word length, with the generating set understood.

\begin{theorem}\label{thm:main}
Suppose $\Gamma$ embeds in $\mathrm{GL}_m(F)$ for some field $F$ and finite $m$, or some finite-index subgroup $H$ contains a nilpotent normal subgroup $N$ with abelian quotient $H/N$. No finite generation of $N$ or splitting of the extension is required. Exactly one of the following holds for all finite symmetric generating sets.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The full walk has zero speed. Under every left-invariant bond law, almost surely all clusters have zero speed.
\item The full walk has positive speed. For each fixed $p\in[0,1]$, almost surely every infinite cluster of Bernoulli bond percolation has positive speed.
\end{enumerate}
The cluster assertions include existence of the limit, conditionally on almost every configuration, for every starting vertex. The almost sure statements are separate for each law.
\end{theorem}

This gives Conjectures 1.4 and 1.5 of \cite{BLS} in the stated classes for edges. Nonamenable Cayley graphs were treated in \cite[Theorem 1.3]{BLS}. For the standard binary lamplighter over $\mathbb Z^d$, Chen and Peres established the zero-speed assertion in dimensions one and two and positive speed for $d\ge3$ above the percolation threshold of the base lattice \cite[Theorems 1.5 and 1.6]{CP}. Theorem~\ref{thm:main} includes these groups for all generating sets and reaches every parameter with infinite clusters. The general questions for all finitely generated groups remain outside this result.

\paragraph{Relation to existing work.}
The prime-quotient test, the low-dimensional counting argument and the ordering of independent switches come from the December 2026 preprint \cite{Nilsson}. A stronger exponential height bound implying Lemma~\ref{lem:alg-sparse} is proved in \cite[Theorem~1]{NilssonHeight}. We supply the required algebraic arguments in full and prove the probabilistic implications for dependent walks. We do not assume the group-level dichotomy of \cite{Nilsson}.

Reversibility supplies a small-ball estimate and a way to handle extensions without a splitting. We use \cite{DERST} and \cite{DLRSV} as external percolation inputs. Combining them with a variance bound under edge insertion gives a local estimate for projections of the walk. Finally we quantify the uncertainty in a switch after all other steps are revealed. A one-sided rule for discarding cuts allows the ordered-box comparison to be used on this path. Entropies use natural logarithms.

\section{From endpoint entropy to speed}\label{sec:upgrade}
Write $d=|S|$. The delayed walk proposes a uniform generator at each step and stays if the edge is closed. The lazy delayed walk also takes a voluntary hold with probability $1/2$ at each tick. Write $p_c(G)$ for the infimum of parameters for which an infinite cluster exists with positive probability.

\begin{lemma}\label{lem:upgrade}
Suppose $G$ has exponential growth. There are no infinite clusters almost surely for $p\le p_c(G)$. Fix $p>p_c(G)$ and suppose the annealed endpoint entropy of the lazy delayed walk from $e$ is not $o(n)$. Then almost surely every infinite cluster has strictly positive ordinary intrinsic speed from every starting point.
\end{lemma}
\begin{proof}
The critical assertion is \cite[Theorem 1]{Hutchcroft}, since the graph is transitive, locally finite and connected. In particular $p_c<1$. The subcritical assertion follows from the definition. For the speed limit we spell out the stationarity argument of \cite[Lemmas 4.1 and 4.2]{BLS} with intrinsic distance.

Tilt the percolation law by the root degree divided by its mean. For ordinary walk the joint law of the configuration and the first successful direction $s$ now has density proportional to the open indicator of $\{e,s\}$ with respect to the original law times counting measure. Rerooting at $s$ and reversing the direction preserves this joint law. Thus the walk viewed from its current vertex is stationary, including the chosen step labels. Intrinsic distances along the path form a stationary subadditive process bounded by the time difference. Kingman's theorem gives a shift-invariant limit $V\in[0,1]$ for distance divided by time.

If $f(\omega)$ is the expectation of $V$ given the initial environment, its conditional expectation given also the first $n$ steps is $f$ of the rerooted environment. This bounded martingale has constant second moment by stationarity, so is constant in time. Martingale convergence identifies it with $V$. Thus $V$ is deterministic given the environment and $f$ agrees across open edges almost surely. The tilt is equivalent to the original law on positive root degrees. Isolated vertices are trivial. Translation and a countable intersection yield a single speed in each cluster from all its vertices.

For the lazy delayed endpoint $X_n$, counting by distance gives
\[
 \mathsf H(X_n)\le\log(n+1)+\log(d+1)\,\mathbb E|X_n|.
\]
If the ordinary intrinsic speed were zero almost surely at the root, inserting holds would give $|X_n|/n\to0$ almost surely. Indeed by time $n$ at most $n$ ordinary steps have been taken, and the maximum of the first $n$ ordinary distances is $o(n)$. Bounded convergence would contradict the entropy hypothesis. Hence a positive-speed infinite cluster exists with positive probability and therefore almost surely by ergodicity of the Bernoulli law. For the last assertion approximate invariant events by finite cylinders and use independence of sufficiently distant translates.

Every infinite cluster is transient almost surely. Indeed the finite Green bound in Lemma~\ref{lem:sw-occupation} below uses only exponential growth, supercriticality and the anchored estimate of \cite{DLRSV}. Its proof is independent of the present lemma. Countable translation gives the assertion at every vertex.

If two infinite clusters with different speeds coexist, open a finite path joining them. Every fixed finite insertion sends the original law to an absolutely continuous one. As the collection of paths is countable, we may assume that all the resulting graphs satisfy the clusterwise constancy already proved. In each old infinite cluster let $D$ consist of the finitely many endpoints of changed edges in it. Some starting point has positive probability of avoiding $D$ forever, by transience and the Markov property applied after a sufficiently late deterministic time. The restricted path law on that event is unchanged by insertion. Distances between old vertices in the same cluster change by at most the old diameter of $D$, since the portion of a new shortest path between its first and last visits to $D$ can be replaced by an old path. Thus each of the two different speeds is still seen with positive probability in the merged cluster from a suitable starting point, a contradiction.
\end{proof}

\section{Abelian layers and reversible labelled walks}
\label{sec:algebra}

We use the prime-quotient test of Nilsson~\cite[Theorem 2]{Nilsson}.
We need two extensions of the ingredients of that test. The small-ball
argument must allow correlations between the increments, and the
separation of monomials must allow an arbitrary fixed bound on the
integer coefficients. We give the details here.

\begin{definition}
A countable group $V$ has property $\mathcal Z$ if the following holds.
Let $(B,\rho)$ be a standard Borel probability space and let
$K(b,db',ds)$ be a probability kernel from $B$ to $B\times V$ whose
labels $s$ belong to a fixed finite set. Suppose the measure
\[
 \rho(db)K(b,db',ds)
\]
is invariant under $(b,b',s)\mapsto(b',b,s^{-1})$. Start at
$b_0\sim\rho$ and at each step draw $(b_{j+1},s_j)$ from
$K(b_j,\cdot)$ independently of the past given $b_j$. The requirement is
\[
 \mathsf H(X_n)=o(n),\qquad X_n=s_0\cdots s_{n-1}.
\]
Here $\mathsf H$ denotes unconditional Shannon entropy with natural
logarithms. In particular the state trajectory is not given to the encoder.
\end{definition}

The reversal assumption implies stationarity of the state process.
The labels need not generate $V$. Throughout this section, a reversible
labelled kernel includes the choice of a probability measure satisfying
the stated reversal assumption. We use the elementary entropy bounds
$\mathsf H(Y_1,\ldots,Y_n)\le\sum_i\mathsf H(Y_i)$
and $\mathsf H(Y)\le\log|\operatorname{supp}Y|$.

Suppose $H\le\Gamma$ has finite index, $N\lhd H$ is nilpotent, and
$Q=H/N$ is abelian. We assume $\Gamma$ finitely generated, so $Q$
is finitely generated as well. Put
\[
 N_1=N,\qquad N_{i+1}=[N,N_i],\qquad M_i=N_i/N_{i+1},
 \qquad R=\mathbb Z[Q].
\]
All $N_i$ are normal in $H$. Conjugation gives each abelian group
$M_i$ an $R$-module structure since $N$ acts trivially on $M_i$.
We allow the layers to be infinitely generated.

For an $R$-module $M$, an element $a\in M$ and a proper prime ideal
$\mathfrak p\supseteq\operatorname{Ann}_R(a)$, set
\[
 C=R/\mathfrak p,\qquad K_0=\operatorname{Frac}(C),\qquad
 D=\operatorname{im}(Q\longrightarrow C^\times).
\]
Write $d$ for the transcendence degree of $K_0$ over its prime field
and $r$ for the torsion-free rank of $D$. Call the pair
$(a,\mathfrak p)$ high-dimensional if
\begin{equation}\label{eq:alg-high}
 \begin{cases}
 d\ge 3 & \text{in positive characteristic},\\
 d\ge 2\ \text{and}\ r\ge 3 & \text{in characteristic zero}.
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:algebra}
Let $\Gamma,H,N,Q$ be as above.
\begin{enumerate}
\item If none of the $M_i$ has a high-dimensional pair, then $\Gamma$
has property $\mathcal Z$. For every finite symmetric generating set
and every fixed left-translation-invariant law of bond percolation,
almost surely on every cluster the simple random walk from every
starting vertex has zero speed in the intrinsic distance.
\item Suppose $(a,\mathfrak p)$ is high-dimensional in $M_i$.
Choose $b\in N_i$ representing $a$. The homomorphism of additive groups
$Ra\to C$ sending $a$ to $1$ by $R$-linearity maps $hbh^{-1}N_{i+1}$ to
$\pi(h)$, where $\pi:H\to Q\to D$ is the natural surjection.
Here $N_i\le\ker\pi$ and $r\ge3$.
In characteristic $l>0$ there is a subgroup $L\simeq\mathbb Z^3$
of $D$ whose elements, viewed in $C$, are linearly independent over
$\mathbb F_l$. In characteristic zero, for every integer $k\ge2$
there exists a subgroup $L=L_k\simeq\mathbb Z^3$ of $D$ for which
\[
   (t_z)_{z\in L}\longmapsto \sum_{z\in L}t_z z
\]
is injective on finitely supported digit functions with
$t_z\in\{0,\ldots,k-1\}$. The element $b$ and the map $\pi$ are
independent of $k$.
\end{enumerate}
Every finitely generated amenable linear group over a field admits
such $H$ and $N$.
\end{theorem}

\subsection{Basic properties and the passage to clusters}

\begin{lemma}\label{lem:alg-index}
Property $\mathcal Z$ holds for finitely generated groups of
subexponential growth and passes to subgroups and finite-index overgroups.
\end{lemma}
\begin{proof}
In a group of subexponential growth the logarithm of the number of
possible endpoints is $o(n)$, since the step set is finite.
For a subgroup use the same labels in the larger group. We prove the
finite-index assertion by a finite permutation representation.
Let $U\le V$ have finite index and property $\mathcal Z$.
Put $E=V/U$ and choose representatives $r_x\in V$ of its left cosets.
For $s\in V$ write
\[
 f_s(x)=r_x^{-1}s r_{s^{-1}x}\in U.
\]
Then $f_{st}(x)=f_s(x) f_t(s^{-1}x)$, and $s$ is determined by its
permutation of $E$ and the values $f_s(x)$.
Given a reversible labelled kernel on $V$, lift its states to $B\times E$
with $\rho$ times uniform measure. A step $(b,b',s)$ sends $(b,x)$
to $(b',s^{-1}x)$ with label $f_s(x)$. This finite-label kernel satisfies
the reversal assumption since $f_{s^{-1}}(s^{-1}x)=f_s(x)^{-1}$ and the
added coordinate is permuted. Its label product started with coordinate
$x$ equals $f_{X_n}(x)$. The entropy with uniform initial coordinate is
$o(n)$ by the assumption on $U$. Conditioning on this coordinate shows
that the average of $\mathsf H(f_{X_n}(x))$ over $x\in E$
is $o(n)$. Since $E$ is finite, adding these entropies and
$\log(|E|!)$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:alg-carne}
For a reversible labelled kernel, let $|\cdot|$ be word length in the
subgroup generated by the labels and their inverses, using this finite
symmetric set. Then
\begin{equation}\label{eq:alg-carne}
 \mathbb P(X_n=g)\le 2\exp(-|g|^2/(2n))\qquad(n\ge1).
\end{equation}
If $\mathsf H(X_n)$ is not $o(n)$, one may restrict $\rho$
to a positive-measure invariant set of states and normalize it,
retaining the reversal assumption, so that for some $c>0$
\begin{equation}\label{eq:alg-escape}
 \mathbb P(|X_n|>cn)\longrightarrow 1.
\end{equation}
In this restriction every sequence of deterministic sets of at most
$\exp(c^2 n/4)$ possible endpoints has probability tending to zero.
\end{lemma}
\begin{proof}
Lift the kernel to the product of $B$ and the generated subgroup by
updating the second coordinate $x$ to $xs$. For $\rho$ times counting
measure the transition operator $P$ is a self-adjoint contraction.
The probability in \eqref{eq:alg-carne} is the matrix coefficient of
$P^n$ between the unit vectors $\mathbf 1_{B\times\{e\}}$ and
$\mathbf 1_{B\times\{g\}}$. If $R_n$ is the simple symmetric walk on
$\mathbb Z$ started at zero, the Chebyshev polynomials
$T_j(\cos t)=\cos(jt)$ satisfy
$P^n=\mathbb E T_{|R_n|}(P)$ by the spectral theorem and the identity
$\mathbb E\cos(tR_n)=(\cos t)^n$. Each polynomial operator has norm at
most one. Those of degree below $|g|$ give zero matrix coefficient by
finite propagation. Using $\mathbb E e^{tR_n}\le e^{nt^2/2}$ gives
\eqref{eq:alg-carne}.

For a finite label alphabet of size at most $q$,
\[
 \mathsf H(X_n)\le \log(n+1)+\mathbb E|X_n|\log(2q+1)
\]
by first specifying the length. If $\liminf |X_n|/n=0$ almost surely,
fix $\epsilon>0$ and call time $i$ bad when
$|s_i\cdots s_{i+j-1}|>\epsilon j$ for every $1\le j\le m$.
The probability $\delta_m$ of this event tends to zero. Starting at
time zero, take a segment witnessing the reverse inequality whenever
possible and take a single step at bad times. Finish the last fewer
than $m$ steps individually. The triangle inequality and stationarity
give $\mathbb E|X_n|\le\epsilon n+n\delta_m+m$, implying zero entropy
rate. Consequently if the entropy is not $o(n)$, the shift-invariant
event $A=\{\liminf |X_n|/n>c\}$ has positive probability for some $c>0$.
Invariance follows by removing a finite prefix.
With $u(b)=\mathbb P_b(A)$ the conditional probabilities given the
history up to $b_i$ are $u(b_i)$. This bounded martingale has constant
second moments, so all its terms are equal almost surely. By martingale
convergence $u(b_0)=\mathbf 1_A$ almost surely. Restricting to $\{u=1\}$
therefore preserves reversal and gives \eqref{eq:alg-escape}.
The final assertion follows by summing \eqref{eq:alg-carne} outside
the ball of radius $cn$.
\end{proof}

\begin{proposition}\label{prop:alg-cluster}
For a finitely generated group with property $\mathcal Z$, the
intrinsic zero-speed assertion of Theorem~\ref{thm:algebra} holds.
\end{proposition}
\begin{proof}
Let $S$ be the symmetric generating set and $q=|S|>0$. Given the
configuration $\omega$, the delayed walk from the identity proposes
one generator uniformly at each tick and moves only if the edge is
open. Denote its position by $Z_i$. Its state $Z_i^{-1}\omega$ has a
kernel with label $s$ on a successful proposal of $s$, and identity
label on a failure. The open move is reversed by
$(\omega,s)\mapsto(s^{-1}\omega,s^{-1})$, preserving the corresponding
weight by translation invariance, and failures are self-loops.
Hence $\mathsf H(Z_n)=o(n)$ under the joint law.

Fixing $\omega$, the delayed transition matrix is symmetric and
stochastic on its cluster. The polynomial argument in
Lemma~\ref{lem:alg-carne} applied to this matrix gives the same bound
with intrinsic distance in place of word length. Thus, for
$D_n=d_\omega(e,Z_n)$,
\[
 \mathbb E D_n^2\le 2n\big(\log 2+
     \mathsf H(Z_n\mid\omega)\big)=o(n^2).
\]
Indeed at the realized endpoint take the negative logarithm of its
conditional point probability and then take expectation. Conditional
entropy is averaged over environments and bounded by the unconditional
entropy.

For completeness, fix $m$ and set
$A_j=d_\omega(Z_{jm},Z_{(j+1)m})$. This sequence is stationary by
rerooting, and $D_{km}\le\sum_{j<k}A_j$. For any $a>0$,
\[
 \mathbb P\left(\sup_{k\ge1}\frac1k\sum_{j<k}A_j>a\right)
 \le \mathbb E A_0/a.
\]
To prove this bound, first restrict to $k\le K$. Mark each index in
$\{0,\ldots,N-1\}$ starting a witnessing interval. From left to right,
take one witnessing interval at the first uncovered mark and skip that
interval. The resulting disjoint intervals cover the marks, so their
number of covered marks is at most $a^{-1}\sum_{j=0}^{N+K-1}A_j$.
Take expectations, divide by $N$, then let $N$ and $K$ tend to infinity
in that order. Since the displacement in an incomplete block is at
most $m$, taking $a=\epsilon m$ gives
\[
 \mathbb P(\limsup_n D_n/n>\epsilon)
 \le \mathbb E D_m/(\epsilon m)\longrightarrow0.
\]

On any nonsingleton cluster the probability of moving at each step
is at least $1/q$. Using independent uniforms to decide whether to
move and then choosing an open neighbor uniformly, the move count
dominates a sum of independent Bernoulli variables with parameter
$1/q$. For the time $T_j$ of the $j$th move, the strong law gives
$\limsup T_j/j\le q$. The embedded simple walk thus satisfies
$D_{T_j}/j\to0$. Singletons are immediate. Disintegrating over
$\omega$, translating and taking a countable intersection over
starting vertices proves the assertion.
\end{proof}

\subsection{Small balls and recurrent projections}

\begin{lemma}\label{lem:alg-ball}
Suppose $Y_i$ is the projection of the label product $X_i$ into a
finitely generated abelian group $D$, with any fixed word length.
For each $\delta>0$ there exists $\alpha_\delta>0$ such that for
all sufficiently large even $n$,
\begin{equation}\label{eq:alg-ball}
 \mathbb P\left(\max_{0\le i\le n}|Y_i|\le\delta\sqrt n\right)
 \ge\alpha_\delta .
\end{equation}
If $D$ has rank at most two then
$\mathbb E|\{Y_i:0\le i<n\}|=o(n)$.
\end{lemma}
\begin{proof}
Lift the state to $B\times D$ by multiplying the second coordinate by
the projected label at each step. Denote the resulting transition
operator by $P$. It is self-adjoint and contractive on $L^2(\nu)$
for $\nu=\rho$ times counting measure. Set
$R_0=\lfloor\delta\sqrt n/2\rfloor$ and let $P_{R_0}$ be the compression
to the states with second coordinate in the ball $B_D(R_0)$, thus
killing at exit. Use the test function
$\phi(b,x)=(1-|x|/R_0)_+$ extended by zero. The labels have bounded
projected length. The squared difference along each edge is
$O(R_0^{-2})$ and is zero unless at least one endpoint lies in the ball.
By reversibility
\[
 \langle\phi,(I-P_{R_0})\phi\rangle\le C_1R_0^{-2}|B_D(R_0)|,
 \qquad
 \|\phi\|_2^2\ge |B_D(\lfloor R_0/2\rfloor)|/4.
\]
Ball volumes in $D$ are comparable to $(1+R_0)^r$ by the decomposition
into free and finite factors. The Rayleigh quotient of $P_{R_0}$ is
therefore at least $1-C_2/R_0^2$. Since $t^n$ is convex for even $n$,
the spectral theorem and Jensen's inequality give, for large $n$,
\[
 \langle\phi,P_{R_0}^n\phi\rangle
 \ge\|\phi\|_2^2(1-C_2/R_0^2)^n .
\]
The left side is bounded above by the sum over starting coordinates in
the ball of survival probabilities with state law $\rho$. Each such
survival implies that the same labels started at the identity remain
within $2R_0$ of it. The labels are sampled independently of the added
coordinate given the state. This proves \eqref{eq:alg-ball}.

For the second assertion put $A=B\times\{1\}$. When $r\le2$ there are
$L^2(\nu)$ functions $v$ equal to one on $A$ with arbitrarily small
$\langle v,(I-P)v\rangle$. In free coordinates use a function of
$j=\|x_{\rm free}\|_\infty$ equal to one for $j\le1$, zero for $j\ge R_0$
and $\log(R_0/j)/\log R_0$ in between, constant along the finite factor.
There are $O(j)$ nearest-neighbor edges between shells $j$ and $j+1$,
and the difference on each is at most $1/(j\log R_0)$. For each of
the finitely many projected steps, write its difference as a sum of
nearest-neighbor differences and use Cauchy--Schwarz and translation
invariance of counting measure. This gives the required energy bound.
For rank zero use the constant one.

To see why this implies return in the possibly infinite measure space,
let $\tau_A$ include time zero and $\tau_A^+$ denote the first strictly
positive hitting time. For $0<t<1$ put $h_t(z)=\mathbb E_z t^{\tau_A}$
with $t^\infty=0$. Then
$0\le h_t\le\sum_{j\ge0}t^jP^j\mathbf 1_A$ is in $L^2(\nu)$.
It equals one on $A$ and satisfies $(I-tP)h_t=0$ off $A$.
Consequently any test function $v$ as above satisfies
\[
 \langle v,(I-tP)v\rangle
 \ge\langle h_t,(I-tP)h_t\rangle
 =\int_A(1-\mathbb E_z t^{\tau_A^+})\,d\nu(z).
\]
The cross term with $v-h_t$ vanishes. Letting $t$ increase to one
and then minimizing over $v$ proves almost sure return from the
initial law $\nu|_A$. Counting each visited position at its last
occurrence and using stationarity of the label sequence gives
\[
 \mathbb E|\{Y_i:0\le i<n\}|
 =\sum_{i=0}^{n-1}\mathbb P_{\nu|_A}(\tau_A^+>n-1-i)=o(n).
\]
Indeed the absence of another visit to $Y_i$ depends only on the
subsequent relative increments.
\end{proof}

\subsection{Extensions by abelian modules}

\begin{lemma}\label{lem:alg-domain}
Let $1\to C\to V\to U\to1$ be an extension of countable groups whose
kernel is the additive group of $C=R/\mathfrak p$ as defined above.
Assume that conjugation factors through $U\to Q\to D$ acting by
multiplication. If $U$ has $\mathcal Z$ and \eqref{eq:alg-high} fails,
then $V$ has $\mathcal Z$.
\end{lemma}
\begin{proof}
Suppose a reversible labelled kernel violates the conclusion and
restrict to the law in \eqref{eq:alg-escape}. Denote the projection of
$X_i$ to $U$ by $\overline X_i$ and that to $D$ by $Y_i$.
Fix $m\ge1$ and divide the path into blocks of $m$ steps plus a final
short block if needed. Let $i_j$ be the initial time of block $j$.
Write the block product as $w_j=c_j\sigma(u_j)$, where $u_j$ is its
image in $U$ and $\sigma:U\to V$ is a fixed section. The values $c_j$
belong to a finite set $F_m\subset C$. Moving them to the left gives
\begin{equation}\label{eq:alg-correction}
 X_n=\left(\sum_j Y_{i_j} c_j\right)\prod_j\sigma(u_j).
\end{equation}
The list $J=(u_j)_j$ determines all $Y_{i_j}$. The projected kernel
retains reversal, so stationarity and property $\mathcal Z$ of $U$ imply
\begin{equation}\label{eq:alg-list}
 \mathsf H(J)\le\lfloor n/m\rfloor
           \mathsf H(\overline X_m)+O_m(1),
 \qquad \mathsf H(\overline X_m)=o(m).
\end{equation}

If $r\le2$, the number $l$ of distinct $Y_{i_j}$ has expectation
$o(n)$ by Lemma~\ref{lem:alg-ball}. Given $J$, it suffices at each
of these $l$ sites to specify the multiplicities of the elements of
$F_m$ used there. These nonnegative counts sum to at most $n$, so
there are at most $\binom{n+l|F_m|}{l|F_m|}$ possibilities. The
expected logarithm is $o(n)$ for fixed $m$, by
$\binom{a}{b}\le(ea/b)^b$, $l\le n$ and concavity of
$x\log(e(1+|F_m|)n/x)$. Thus the entropy of $X_n$ is at most
$\mathsf H(J)+o(n)$ for fixed $m$. Sending first $n$ and
then $m$ to infinity in \eqref{eq:alg-list} contradicts
\eqref{eq:alg-carne} and \eqref{eq:alg-escape}.

It remains to treat $d\le2$ in positive characteristic and $d\le1$
in characteristic zero. For $R_0\ge1$, let $\mathcal S_{m,n}(R_0)$ be
the set of sums of at most $n$ terms $ya$ with $y\in D$, $|y|\le R_0$
and $a\in F_m$. As in the counting argument of
\cite[Lemma 8]{Nilsson}, there is a constant $C_*$ independent of $m$
such that for every fixed $m$ and $\delta>0$,
\begin{equation}\label{eq:alg-count}
 \limsup_{n\to\infty} n^{-1}
 \log|\mathcal S_{m,n}(\lceil\delta\sqrt n\rceil)|\le C_*\delta^2 .
\end{equation}
Indeed $K_0$ is generated over its prime field $k_0$ by finitely many
elements of $D$. Choose a transcendence basis $t_1,\ldots,t_d$ among
them. Fix a vector space basis of $K_0$ over $k_0(t_1,\ldots,t_d)$,
a finite extension. The multiplication matrices of a fixed symmetric
generating set of $D$ and the identity have a common polynomial
denominator $f$. In characteristic zero clear rational denominators
so the polynomial coefficients are integers. Use a separate common
denominator $f_m$ for the vectors in $F_m$. Pad all products to $R_0$
steps using the identity. Every sum then has common denominator
$f^{R_0}f_m$ and numerator degrees at most $L R_0+L_m$.
In characteristic zero all numerator coefficients have absolute value
at most $n\exp(LR_0+L_m)$, by submultiplicativity of the sum of the
absolute values of the polynomial coefficients over all matrix
entries. Only $L_m$ depends on $m$. Counting coefficients gives, with $C_3$ independent of $m$,
\[
 \log|\mathcal S_{m,n}(R_0)|\le
 \begin{cases}
 C_3(1+LR_0+L_m)^d & \text{in positive characteristic},\\
 C_3(1+LR_0+L_m)^d(1+LR_0+L_m+\log n)
     & \text{in characteristic zero}.
 \end{cases}
\]
This proves \eqref{eq:alg-count}.

Choose $\delta$ so that $C_*\delta^2<c^2/16$, using $c$ from
\eqref{eq:alg-escape}. With $\alpha_\delta$ from \eqref{eq:alg-ball},
choose $m$ so large that \eqref{eq:alg-list} gives
$\mathsf H(J)<\alpha_\delta c^2 n/32$ for large $n$.
By Markov's inequality applied to the information of $J$, a set of
at most $\exp(c^2 n/16)$ lists has probability at least
$1-\alpha_\delta/2$. For large even $n$ this event intersects the
small-ball event with probability at least $\alpha_\delta/2$.
By \eqref{eq:alg-correction} and \eqref{eq:alg-count} the number
of possible endpoints on the intersection is at most
$\exp(c^2 n/16)\exp(c^2 n/8)$. This contradicts
Lemma~\ref{lem:alg-carne}.
\end{proof}

\begin{lemma}\label{lem:alg-module}
Let $1\to A\to V\to U\to1$ be an extension of countable groups with
abelian kernel and conjugation action factoring through $U\to Q$.
Suppose that $U$ has property $\mathcal Z$ and that the $R$-module
$A$ has no high-dimensional pair. Then $V$ has property $\mathcal Z$.
\end{lemma}
\begin{proof}
First suppose $A$ is finitely generated over $R$. Since $Q$ is
finitely generated abelian, $R$ is a quotient of a polynomial ring
over $\mathbb Z$ in finitely many variables, allowing variables for
inverse generators as well. Thus $R$ is Noetherian by the Hilbert
basis theorem. There is a finite prime filtration
\[
 0=A_0\subsetneq A_1\subsetneq\cdots\subsetneq A_h=A,\qquad
 A_j/A_{j-1}\simeq R/\mathfrak p_j .
\]
To construct it choose a nonzero element of each nonzero remaining
quotient with annihilator maximal by inclusion. If $ab$ annihilates
this element but $b$ does not, its multiple by $b$ is nonzero with
the same annihilator by maximality. Thus $a$ belongs to the original
annihilator. This proves primality. Adjoin the corresponding cyclic
submodule and use the ascending chain condition to terminate.
Each $\mathfrak p_j$ contains the annihilator of a lift in $A$ of the
cyclic generator, so fails \eqref{eq:alg-high}. The $A_j$ are normal
in $V$. Starting with $V/A_h=U$, apply Lemma~\ref{lem:alg-domain}
successively down to $V/A_0$, as all intermediate actions still factor
through $U\to Q$.

Now allow arbitrary countable $A$. Compress each full block of $m$
steps into one transition with product label $w$. Reversing a
stationary block reverses its product, so this is again a reversible
labelled kernel. For $u$ the image of $w$ in $U$, sample a lift
$r$ from a fixed law $\sigma_u$ with at most two atoms, using fresh
randomness at each block. Choose $\sigma_{u^{-1}}$ to be the
pushforward of $\sigma_u$ by inversion. This is achieved by pairing
inverse representatives and, for self-inverse $u$, mixing a lift
with its inverse in equal proportions.

Write $c=wr^{-1}$ and replace $w$ by the label $(c,u)$ in the split
extension $A\rtimes U$. The pair $w^{-1},r^{-1}$ gives
$w^{-1}r=r^{-1}c^{-1}r$, which in additive notation is
$-u^{-1}\cdot c$. Thus the new kernel retains reversal.
For fixed $m$ the finitely many possible $c$ generate a finitely
generated $R$-submodule $A^{(m)}$. An element has the same annihilator
there as in $A$, so the first part applies to $A^{(m)}\rtimes U$.
The product of the new labels over the full blocks has entropy $o(n)$
for fixed $m$.

Its first component is exactly the product of the original correction
terms moved to the left by conjugation. Hence this component, the
ordered list of sampled lifts, and the final fewer than $m$ labels
recover the original endpoint. Each lift has entropy at most
$\mathsf H(\overline X_m)+\log2$, where $\overline X_m$ is
the projection to $U$. We conclude that
\[
 \limsup_n n^{-1}\mathsf H(X_n)
 \le m^{-1}\big(\mathsf H(\overline X_m)+\log2\big)
 \longrightarrow0\qquad(m\to\infty).
\]
In particular the length of the prime filtration need not be bounded
uniformly in the block length.
\end{proof}

\subsection{Separation of monomials with bounded coefficients}

For the critical characteristic-zero case we give a bounded-coefficient
version of the separation argument in \cite[Lemma 7]{Nilsson}.
We include a proof of the existence of the required root off the
unit circle. The bound on the coefficients will be chosen before the
sublattice.

\begin{lemma}\label{lem:alg-sparse}
Let $P\in\mathbb Z[X_1^{\pm1},\ldots,X_s^{\pm1}]$ be primitive and
irreducible in the Laurent ring over $\mathbb Q$, and suppose that
$P$ divides no $X^v-1$ for $0\ne v\in\mathbb Z^s$. For each fixed
$B_0\ge1$ and all sufficiently large integers $\ell$, $P$ divides
no nonzero finite sum
\[
 U=\sum_{\alpha\in\mathbb Z^s} c_\alpha X^{\ell\alpha},
 \qquad c_\alpha\in\mathbb Z,\quad |c_\alpha|\le B_0.
\]
\end{lemma}
\begin{proof}
Choose a primitive integer linear functional on the exponent lattice
separating the exponents in $P$. If a specified vertex of the Newton
polytope is to be maximal, choose a rational functional in its open
normal cone avoiding the finitely many forbidden hyperplanes, then
clear denominators and divide by the common divisor. Take this
functional as the last coordinate of a unimodular change of basis.
The change preserves the sublattice $\ell\mathbb Z^s$.
Write the new variables as $(z,y)$ with $s-1$ coordinates in $z$.
By multiplying $P$ by a monomial, arrange that its lowest and highest
$y$-degrees are zero and $w\ge1$. The corresponding coefficients are
nonzero integer multiples of single Laurent monomials in $z$.

\smallskip\noindent
\emph{A vertex coefficient has absolute value at least two.}
Make that vertex highest, with coefficient $a z^u$ in the polynomial
in $y$. Assume $P\mid U$. For each $\ell$th root of unity $\zeta$ put
\[
 P_\zeta(z,y)=\zeta^{-w}P(z,\zeta y),\qquad
 W=\prod_{\zeta^\ell=1}P_\zeta .
\]
Every $P_\zeta$ divides $U$ since twisting fixes $U$. The leading
$y$-coefficient of $W$ is $(a z^u)^\ell$. Its coefficients are
algebraic integers fixed by the cyclotomic Galois group and hence are
integers. Moreover $W$ is primitive. Indeed, for each rational prime
$p$ reduce modulo a maximal ideal over $p$ in the cyclotomic integer
ring. Each $P_\zeta$ remains nonzero by primitivity of $P$ since
twisting only multiplies each coefficient by a unit. Their product
therefore remains nonzero.

We bound multiplicities over the complex Laurent ring to allow for
splitting of $P$. Every nonunit irreducible factor has positive
$y$-width (highest minus lowest exponent), since otherwise it would
divide the leading $y$-coefficient, which is a unit in the complex
Laurent ring in $z$. Widths add, so $P$ has at most $w$ irreducible
factors counted with multiplicity. For each such factor $J$ and each
fixed irreducible factor of $W$, at most $w$ choices of $\zeta$
give an associate of that fixed factor in $J(z,\zeta y)$. Indeed two
associate twists have the same finite support and thus differ by a
constant. Comparing their extreme $y$-terms shows that the ratio of
the roots of unity raised to the $y$-width of $J$ is one.
Each irreducible factor of $W$ therefore has multiplicity at most
$w^2$, proving $W\mid U^{w^2}$ over $\mathbb C$. Divisibility descends
to $\mathbb Q$ by solving the rational linear equations for the
coefficients of a quotient on the same finite support. Gauss's lemma
and primitivity then give an integer Laurent quotient.
Order exponents first by $y$-degree and then lexicographically in $z$.
The leading coefficients multiply, so $|a|^\ell\le B_0^{w^2}$,
impossible for large $\ell$.

\smallskip\noindent
\emph{All vertex coefficients have absolute value one.}
When $|z_j|=1$ for every $j$, the leading and constant coefficients
in $y$ both have modulus one. The product of the moduli of the roots
is therefore one. We claim that for some such $z$ there is a root
of modulus greater than one.

Otherwise all roots of all these fibers are on the unit circle.
If the $z_j$ are $n$th roots of unity, a root $\lambda$ of this fiber
is an algebraic integer since division by the leading coefficient
gives a monic polynomial over the algebraic integers. All conjugates
have modulus one, being roots of other fibers over the torus.
Consequently $\lambda$ is a root of unity. Indeed the positive
powers of $\lambda$ have bounded degree and their monic minimal
polynomials have uniformly bounded integer coefficients by the
elementary symmetric functions of their conjugates. There are only
finitely many possible values of these powers.

Let $l$ be the order of $\lambda$ and $m=\operatorname{lcm}(n,l)$.
For a primitive $n$th root $\zeta_n$, the cyclotomic degree formula
and the fiber equation yield
\[
 \varphi(m)/\varphi(n)
 =[\mathbb Q(\zeta_n,\lambda):\mathbb Q(\zeta_n)]\le w.
\]
For $a=m/n$ the prime-power formula gives
$\varphi(a)\le\varphi(m)/\varphi(n)$. Hence there are only finitely
many possibilities for $a$, for instance by
$\varphi(a)\ge\sqrt{a/2}$, also immediate prime by prime.
Taking their common multiple $C_0$, we have $\lambda^{C_0 n}=1$
at every such grid point.

Write $z_j=e^{2\pi i\theta_j}$. Irreducibility in characteristic zero
makes $P$ separable in $y$ over $\mathbb Q(z)$. Its discriminant does
not vanish identically on the torus, since a Laurent polynomial
vanishing on an open part of the torus vanishes identically by the
one-variable identity theorem in successive coordinates.
On a sufficiently small real open cube choose a smooth simple root
branch $\lambda(\theta)=e^{2\pi i h(\theta)}$ with $h$ real.
For neighboring grid points $\theta,\theta+e_j/n$ of
$n^{-1}\mathbb Z^{s-1}$ in that cube, we have
\[
 C_0 n\big(h(\theta+e_j/n)-h(\theta)\big)\in\mathbb Z.
\]
Approximating any interior point by these grids shows that
$C_0\partial_j h$ is everywhere integral. By continuity these
derivatives are constant, so $C_0 h(\theta)=v\cdot\theta+c$ with
$v\in\mathbb Z^{s-1}$ and $c\in\mathbb Q$ by evaluation at a rational
point. Choose $b\ge1$ with $bc\in\mathbb Z$. Then
$\lambda^{C_0 b}=z^{bv}$ throughout the cube. If there are no $z$
variables, the root-of-unity conclusion alone gives the same relation.
If $P$ and $y^{C_0 b}-z^{bv}$ were coprime over $\mathbb Q(z)$, a
B\'ezout identity with denominators cleared would give a nonzero
polynomial in $z$ vanishing on that cube. Thus $P$ divides this
binomial, and Gauss's lemma and multiplication by a Laurent unit
contradict our assumption. This proves the claim.

Choose a small positively oriented circle $\mathcal C$ enclosing a
root of modulus greater than one, with closed disk in $|y|>r_0>1$
and no roots on the circle. On a small open cube of parameters no
root lies on $\mathcal C$ and the number $b_0>0$ of enclosed roots
counted with multiplicity stays constant. For $j\ge0$ put
\[
 J_j(\theta)=\frac{1}{2\pi i b_0}\int_{\mathcal C}
         y^{-j}\frac{\partial_y P(z,y)}{P(z,y)}\,dy .
\]
By residues this is the average of $y^{-j}$ over the enclosed roots,
in particular $J_0(\theta)=1$. Derivatives of every fixed order on
a smaller closed cube are $O(r_0^{-j})$ by differentiation of the
quotient on the contour. Choose a smooth probability density $\psi$
supported in the smaller cube. For $u\in\mathbb Z^{s-1}$, integration
by parts $s+1$ times in a coordinate of maximal absolute frequency
when $u\ne0$ gives
\[
 \left|\int\psi(\theta) z^u J_j(\theta)\,d\theta\right|
 \le C_4 r_0^{-j}(1+\|u\|_\infty)^{-s-1}.
\]
For $s=1$ omit the parameter integral and use the geometric bound alone.
The right side is summable over all $(u,j)\in
\mathbb Z^{s-1}\times\mathbb Z_{\ge0}$.

If $P\mid U$, divide $U$ by the monomial part of one term of maximum
$y$-degree. The resulting polynomial has a nonzero integer constant
term. Every other term is $c_{u,j}z^u y^{-j}$ with $j\ge0$,
$(u,j)\ne0$, every coordinate divisible by $\ell$, and
$|c_{u,j}|\le B_0$. Average the identity at the enclosed roots and
integrate against $\psi$. The absolute value of the total contribution
of the nonconstant terms is bounded by $B_0$ times the corresponding
tail of the summable bound, tending to zero as $\ell\to\infty$.
It cannot cancel the constant term. This proves the lemma.
\end{proof}

\subsection{Proof of the algebraic alternatives}

\begin{proof}[Proof of Theorem~\ref{thm:algebra}]
Suppose first there is no high-dimensional pair. The quotient
$Q=H/N_1$ has polynomial growth and hence property $\mathcal Z$.
Apply Lemma~\ref{lem:alg-module} in succession to
\[
 1\longrightarrow M_i\longrightarrow H/N_{i+1}
       \longrightarrow H/N_i\longrightarrow 1 .
\]
The actions factor through the same quotient $Q$. The lower central
series reaches the trivial group in finitely many steps by
nilpotence, giving property $\mathcal Z$ for $H$ and then for $\Gamma$
by Lemma~\ref{lem:alg-index}. Proposition~\ref{prop:alg-cluster}
gives the asserted cluster statement.

Now let $(a,\mathfrak p)$ be high-dimensional. The map
$Ra\to C$ defined by $fa\mapsto f+\mathfrak p$ is well-defined and
surjective because $\mathfrak p$ contains $\operatorname{Ann}_R(a)$.
The asserted formula on conjugates follows from the module action.
The inclusion $N_i\le\ker\pi$ holds because $N_i\le N$.
If $d\ge3$, choose three algebraically independent elements of $D$.
This is possible because $D$ generates $K_0$ over its prime field.
Their Laurent monomials are linearly independent over the prime field,
so they generate the desired subgroup, in either characteristic.

The remaining case has characteristic zero, $d=2$ and $r\ge3$.
Choose two algebraically independent elements of $D$ and extend them
to a multiplicatively independent triple, using the rank assumption.
The ideal of rational Laurent polynomial relations on this triple
is generated by one irreducible polynomial. Indeed take the minimal
polynomial of the third element over the rational function field of
the first two, clear denominators, take the primitive part and use
Gauss's lemma followed by localization. Choose an integer primitive
representative $P$. Multiplicative independence excludes divisibility
of any $X^v-1$, $v\ne0$, by $P$. For the prescribed digit bound apply
Lemma~\ref{lem:alg-sparse} with $B_0=k-1$ and raise all three multipliers
to the same sufficiently large power $\ell$. A collision of two
digit functions on the subgroup they generate would give a nonzero
multiple of $P$ of the prohibited form. Only the subgroup has changed.

Finally, by the Tits alternative and virtual triangularization
\cite[Theorem 0.1 and the following remark]{Breuillard}, a finitely
generated linear group over any field either contains a nonabelian
free subgroup or has a finite-index subgroup simultaneously triangular
over the algebraic closure. Amenability excludes the first case.
For the triangular subgroup take $N$ to be the kernel of the diagonal
map. Its quotient is abelian and $N$ is contained in the unitriangular
group, which is nilpotent. Indeed, for $J$ the ideal of strictly upper
triangular matrices in the upper triangular algebra,
$[1+J^i,1+J^j]\subseteq1+J^{i+j}$ and $J$ is nilpotent.
\end{proof}

\section{Projected return probabilities on the infinite clusters}
\label{sec:projection}

Let $G=\operatorname{Cay}(\Gamma,S)$ be a Cayley graph of exponential
growth, with $S$ finite and symmetric, $e\notin S$, and $d=|S|$.
Write $e$ for the identity of $\Gamma$. Fix a finite-index subgroup
$H\leq\Gamma$ and an epimorphism $\pi:H\to\mathbb Z^r$, where $r\geq1$.
Choose representatives $\mathcal T$ so that
$\Gamma=\bigsqcup_{a\in\mathcal T}Ha$ and $e\in\mathcal T$. Put
\[
 q(x)=\pi(xa^{-1})\quad\text{if }x\in Ha .
\]
We do not require $H$ to be normal.

Let $\omega$ be independent bond percolation of parameter $p>p_c(G)$,
with law $\mathbb P_p$ and expectation $\mathbb E_p$. Write $C_x$ for
the cluster of $x$, and put $I_x=\mathbf 1_{\{|C_x|=\infty\}}$.
Under $P_x^\omega$, the delayed walk $(Z_n)$ starts at $x$ and at each
step proposes a uniformly chosen $s\in S$. At $u$ it moves to $us$ if
$\{u,us\}$ is open and stays at $u$ otherwise. Define
\[
 a_n(b)=\mathbb E_p\big[I_e P_e^\omega(q(Z_n)=b)\big],
 \qquad b\in\mathbb Z^r.
\]

\begin{theorem}\label{thm:projection}
For every $\epsilon>0$ there is $C_\epsilon<\infty$ such that
\begin{equation}\label{eq:proj-point}
 \sup_{b\in\mathbb Z^r}a_n(b)
 \le C_\epsilon(1+n)^{-r/2+\epsilon}.
\end{equation}
There are $c,C>0$ such that for $n\ge1$ and $R\ge0$,
\begin{equation}\label{eq:proj-tail}
 \mathbb E_p P_e^\omega\big(\|q(Z_n)\|_\infty>R\big)
 \le C\exp(-cR^2/n).
\end{equation}
In particular, if $r\ge3$, then
\begin{equation}\label{eq:proj-sum}
 \sum_{n\ge0}\sum_{w\in\mathbb Z^{r-3}}
 \sup_{z\in\mathbb Z^3}a_n(z,w)<\infty .
\end{equation}
The conclusions persist if the event in the probability is further
restricted to $Z_n\in H$, or to any given terminal coset.
They also hold for the delayed walk with an additional independent
probability $1/2$ of holding at each tick.
\end{theorem}

All constants in this section may depend on $G,p,H,\pi,\mathcal T$ and
on the indicated exponents. A nonnegative quantity is called rapidly
decreasing in $t$ if it is at most $C_M(1+t)^{-M}$ for every $M>0$.

The proof has two steps. We first control the effect of inserting edges
on the projected transition probabilities. The resulting variance
estimate lets us apply a Nash inequality to a deterministic mean on the
coset space. Throughout the proof the Markov chain runs on the original
percolation configuration. No Markov property of its projection is used.

\subsection{The heat equation and its projected energy}

Write $P^\omega$ for the one-step delayed transition operator and
$P_t^\omega=\exp(t(P^\omega-I))$ for its Poisson mixture of mean $t$.
Here $I$ denotes the identity operator. Each open edge has rate $1/d$.
The kernel is symmetric and has row sums one. Put $K=\ker\pi$ and
$Y=\Gamma/K$. This is a coset space with the left action of $\Gamma$,
which induces the orthogonal operators $T_g\delta_y=\delta_{gy}$ on
$\ell^2(Y)$. Fix $y_0\in Y$ and set
\[
 h_t^\omega(x)=\sum_{u\in\Gamma}P_t^\omega(x,u)\delta_{uy_0}.
\]
This is a probability vector, of $\ell^2$ norm at most one. All bounds
below are uniform in $y_0$. We use $\|\cdot\|$ for the norm on
$\ell^2(Y)$ and $L^q$ for moments over the environment. We often suppress
the superscript $\omega$.

Write $(\tau_x\omega)_{\{u,v\}}=\omega_{\{xu,xv\}}$ and
$\omega_s=\omega_{\{e,s\}}$. Then
$h_t^\omega(x)=T_x h_t^{\tau_x\omega}(e)$. On the space
$\mathcal H=L^2(\mathbb P_p;\ell^2(Y))$ consider
\[
 \mathcal P f(\omega)=\frac1d\sum_{s\in S}
 \left[\omega_s T_s f(\tau_s\omega)+(1-\omega_s)f(\omega)\right].
\]
This is a self-adjoint contraction. Indeed, on open steps
$(\omega,s)\mapsto(\tau_s\omega,s^{-1})$ preserves the joint measure
$\omega_s\,d\mathbb P_p(\omega)$ times counting measure on $S$, and
$T_s^*=T_{s^{-1}}$. The same change of variables and Jensen's inequality
give the contraction bound. Multiplication by $I_e$ commutes with
$\mathcal P$, since the endpoints of an open step lie in the same cluster.
Iteration and Poisson mixing give
\[
 I_e h_t^\omega(e)=e^{-t(I-\mathcal P)}(I_e\delta_{y_0}).
\]
Define
\begin{align*}
 A(t)&=\mathbb E_p[I_e\|h_t(e)\|^2],\\
 E(t)&=\frac1d\sum_{s\in S}\mathbb E_p
       [I_e\omega_s\|h_t(s)-h_t(e)\|^2].
\end{align*}
By self-adjointness, $A(t)=\mathbb E_p[I_e h_{2t}(e)(y_0)]$.
Expanding the quadratic form of $I-\mathcal P$ by reversal of open steps
and applying the spectral theorem yields
\begin{equation}\label{eq:proj-energy}
 E(t)=-A'(t),\qquad E(t)\text{ is nonincreasing},\qquad
 E(t)\le 2A(t/2)/t \quad(t>0).
\end{equation}
The last inequality follows by integrating over $[t/2,t]$.
We also have $E(t)\le4$.

\subsection{Geometric estimates and the unprojected heat kernel}

We count unoriented boundary edges. The isoperimetric profile satisfies
\[
 \Phi_G(n)=\inf_{n\le |W|<\infty}|\partial_G W|\ge c n/\log(n+1)\ge c_\eta n^{1-\eta}
 \qquad(0<\eta<1).
\]
To see this, take $|W|=k$ and choose $R=O(\log(k+1))$ such that
$|B_G(e,R)|\ge2k$, using exponential growth. Summing the number of $w\in W$
with $wg\in W$ over $g\in B_G(e,R)$ gives at most $k^2$. Some $g$ thus
takes at least $k/2$ of the points out of $W$ by right multiplication.
Follow a fixed shortest word for $g$ from each such point and count the
first exit edges. At any fixed step the exit edges are distinct, since
their endpoints inside $W$ are images of distinct starting points under
the same right multiplication. Thus $R|\partial_G W|\ge k/2$.

Let $\rho_x$ be the distance in $G$ from $x$ to the union of the infinite
clusters. Theorems~1 and~2 of \cite{DERST} give
\begin{equation}\label{eq:proj-hole}
 \mathbb P_p(n\le |C_x|<\infty)\le C e^{-c n^{3/4}},
 \qquad
 \mathbb P_p(\rho_x>m)\le C\exp(-c a^{3m/4})
\end{equation}
for some $a>1$. In detail, Theorem~1 bounds the first probability by
$\exp(-c\Phi_G(n))$. Theorem~2 bounds by $e^{-cn}$ the probability that
a finite set $D$ has finite cluster union $C_D$ and that every finite
superset of $C_D$ has boundary at least $n$. Take $D=B_G(x,m)$ and
$n=\Phi_G(|D|)$, and use $|D|\ge a^m$ for large $m$. These results
apply since $G$ is infinite, connected, locally finite and transitive,
and the independent bond parameter is strictly supercritical.

Almost surely each $x$ now has a nearest infinite-cluster vertex $\zeta_x$.
Break ties by the first $x^{-1}\zeta_x$ in a fixed enumeration of $\Gamma$.
In particular $\zeta_x(\omega)=x\zeta_e(\tau_x\omega)$.
For $I_x=1$, let $\Phi_{C_x,x}(n)$ be the infimum of $|\partial_{C_x}W|$
over finite connected sets $W$ in $C_x$ containing $x$ with $|W|\ge n$.
Theorem~1 of \cite{DLRSV}, under the same hypotheses, gives
\[
 \mathbb P_p(I_x=1,\ \Phi_{C_x,x}(n)<c\Phi_G(n))
 \le \exp(-c\Phi_G(n)).
\]
Let $D_x$ be one plus the last failing scale in this inequality,
setting $D_x=1$ if there is no failure or if $I_x=0$. The union bound
gives a rapidly decreasing tail for $D_x$. The choice is equivariant
under left translations. In particular, whenever $I_x=1$,
\begin{equation}\label{eq:proj-anchored}
 |\partial_{C_x}W|\ge c_\eta D_x^{-1}|W|^{1-\eta}
\end{equation}
for every finite connected $W\subset C_x$ containing $x$. For $|W|<D_x$
use the fact that $W$ has at least one boundary edge.

\begin{lemma}\label{lem:proj-rapid}
The function $B(t)=\mathbb E_p[I_e P_{2t}^\omega(e,e)]$
is rapidly decreasing.
\end{lemma}

\begin{proof}
Put $u(y)=P_t^\omega(e,y)$. By symmetry
$B(t)=\mathbb E_p[I_e\|u\|_2^2]$, and
\[
 -B'(t)=\frac2d\mathbb E_p\left[I_e
    \sum_{\{x,y\}\in\omega}|u(x)-u(y)|^2\right].
\]
As in \eqref{eq:proj-energy}, $-B'(t)\le2B(t/2)/t$.

Fix $M\ge1$, let $t\ge2$, and set
$\alpha=t^{-M}$, $R=t^{1/8}$ and $\eta=1/(8M)$.
On $\{I_e=1\}$ put $f=(u-\alpha)_+$. Its support has size at most
$\alpha^{-1}$. Call a vertex $y$ good if $D_y\le R$. Each connected
component $W$ of a positive superlevel set of $f^2$ containing a good
vertex satisfies $|\partial_{C_e}W|\ge c_\eta R^{-1}\alpha^\eta |W|$
by \eqref{eq:proj-anchored}. All components lie in $C_e$.
Integrating in the level and using Cauchy--Schwarz gives
\begin{align*}
 c_\eta R^{-1}\alpha^\eta\sum_{D_y\le R} f(y)^2
 &\le \sum_{\{x,y\}\in\omega}|f(x)^2-f(y)^2|\\
 &\le C_d \|u\|_2
       \left(\sum_{\{x,y\}\in\omega}|u(x)-u(y)|^2\right)^{1/2}.
\end{align*}
Here the last step uses $|f(x)-f(y)|\le |u(x)-u(y)|$.
Truncating costs at most $2\alpha\sum_y u(y)=2\alpha$ in squared norm.
The expected loss from the bad vertices, weighted by $I_e$, is at most
\[
 \mathbb E_p\left[I_e\sum_y P_t^\omega(e,y)\mathbf1_{\{D_y>R\}}\right]
 =\mathbb P_p(I_e=1,D_e>R).
\]
Indeed, reroot at $y$, use symmetry, and sum over $y^{-1}$, observing
that a nonzero kernel entry joins points of the same cluster.
Taking expectations and applying Cauchy--Schwarz once more yields
\begin{align*}
 B(t)&\le C_M t^{-M}+C_M t^{1/4}\sqrt{B(t)(-B'(t))}\\
 &\le C_M t^{-M}+\tfrac12 B(t)+C_M t^{-1/2}B(t/2).
\end{align*}
Starting from $B\le1$ and substituting this bound finitely many times
improves the decay exponent by $1/2$ at each step up to $M$.
\end{proof}

Let $L_y=\#\{x:\zeta_x=y\}$. By \eqref{eq:proj-hole} and the
at-most-exponential growth of balls, for every finite $q\ge1$,
\[
 \|L_e\|_{L^q}\le\sum_x\mathbb P_p(\zeta_x=e)^{1/q}<\infty .
\]
We also need rapid decay for the weighted kernel. More precisely,
\begin{equation}\label{eq:proj-weight}
 W_s=\sum_x P_s^\omega(\zeta_x,e)^2,\qquad
 \|W_s\|_{L^q}\ \text{is rapidly decreasing for every finite }q\ge1 .
\end{equation}
In fact,
\[
 W_s\le\sqrt{I_e P_{2s}^\omega(e,e)}\sum_y L_y P_s^\omega(y,e).
\]
The first factor bounds each entry in the sum of squares, by the squared
norm of the column. When $I_e=0$ all those entries vanish. By Jensen's
inequality and rerooting, the $k$-th moment of the second factor is at
most $\mathbb E_p L_e^k$ for $k\ge1$. The first factor has rapidly
decreasing moments by Lemma~\ref{lem:proj-rapid} and boundedness by one.
H\"older's inequality proves \eqref{eq:proj-weight}.

\subsection{Two estimates for inserting edges}

Fix $0<\delta<1$ and $M\ge1$. Constants in the next estimates may
depend on both. For $t\ge2$ define
\[
 U(t)=\big(A(t/4)/t\big)^{(1-\delta)/2}+t^{-M}.
\]
If $k>M+2$, then \eqref{eq:proj-energy} and $E\le4$ give
\begin{equation}\label{eq:proj-convol}
 \int_0^t(1+s)^{-k}E(t-s)^{(1-\delta)/2}\,ds\le C U(t)
\end{equation}
by splitting at $s=t/2$.

For a fixed finite set of edges $J$, write $\omega^J=\omega\cup J$.
Differentiating $P_s^\omega h_{t-s}^{\omega^J}$ and integrating gives
\begin{align}
 h_t^\omega(x)-h_t^{\omega^J}(x)
 &=\frac1d\sum_{\{u,v\}\in J\setminus\omega}\int_0^t
 \big[P_s^\omega(x,u)-P_s^\omega(x,v)\big]\notag\\
 &\hspace{39mm}\cdot
 \big[h_{t-s}^{\omega^J}(u)-h_{t-s}^{\omega^J}(v)\big]\,ds .
 \label{eq:proj-duhamel}
\end{align}
The generators are bounded on bounded $\ell^2(Y)$-valued functions of $x$.
If $I_x=1$ and $P_s^\omega(x,u)>0$, then $u$ already belongs to an
infinite cluster. In particular, after insertion, the edge $\{u,v\}$
belongs to an infinite cluster in the new configuration. Hence, when
estimating contributions to \eqref{eq:proj-duhamel} with $I_x=1$, we may
include the new infinite-cluster indicator $I_u^J$ in the edge difference.
Write
\[
 D_b^J(u,v)=I_u^J\|h_b^{\omega^J}(u)-h_b^{\omega^J}(v)\|,
 \qquad \{u,v\}\in J.
\]
Under the original, unconditional product law, $\omega^J$ has the law
conditioned on every edge in $J$ being open. Translation invariance and
the definition of $E$ therefore imply
\begin{equation}\label{eq:proj-inserted}
 0\le D_b^J(u,v)\le2,\qquad
 \mathbb E_p[D_b^J(u,v)^2]\le d p^{-|J|}E(b).
\end{equation}

\begin{lemma}\label{lem:proj-fixed}
For any two fixed vertices $v,w$,
\[
 \left\| I_v I_w\|h_t^\omega(v)-h_t^\omega(w)\|\right\|_{L^2}
 \le C e^{C d_G(v,w)} U(t).
\]
\end{lemma}

\begin{proof}
Choose a fixed shortest path $J$ between $v$ and $w$. On $I_v I_w=1$,
the inserted path lies in an infinite cluster. Summing the differences
along it after insertion costs at most
$|J|(d p^{-|J|} E(t))^{1/2}$ in $L^2$, by \eqref{eq:proj-inserted}.
This is bounded as claimed by \eqref{eq:proj-energy}.
For the changes at either endpoint $x$, use \eqref{eq:proj-duhamel}.
Each kernel entry there satisfies
$I_x P_s^\omega(x,u)\le\sqrt{I_xP_{2s}^\omega(x,x)}$.
H\"older's inequality with reciprocal exponents
$\delta/2,(1-\delta)/2$ summing to $1/2$ bounds the $L^2$ norm of the
product of this entry and $D_{t-s}^J(u,v')$ by
\[
 C_k(1+s)^{-k}\big(d p^{-|J|} E(t-s)\big)^{(1-\delta)/2}
\]
for each edge $\{u,v'\}$ on the path. Here we used
Lemma~\ref{lem:proj-rapid} for the first factor and interpolated
\eqref{eq:proj-inserted} with the bound by two for the second.
Minkowski's inequality and \eqref{eq:proj-convol} finish the estimate.
\end{proof}

\begin{lemma}\label{lem:proj-onesite}
For the nearest infinite-cluster vertex chosen in the original
configuration,
\[
 \left(\sum_{j\in E(G)}
 \mathbb E_p\|h_t^\omega(\zeta_e)-h_t^{\omega^{\{j\}}}(\zeta_e)\|^2
 \right)^{1/2}\le C U(t).
\]
\end{lemma}

\begin{proof}
Apply Minkowski's inequality in $\ell^2(E(G);L^2)$ to
\eqref{eq:proj-duhamel} with $J=\{j\}$. Split the difference of kernel
entries into two terms and sum the two endpoint contributions by oriented
edges. Up to a constant the square of the integrand in the resulting
bound is at most
\begin{align*}
 &\sum_{u\in\Gamma}\sum_{a\in S}
 \mathbb E_p\left[P_s^\omega(\zeta_e,u)^2
 \big[D_{t-s}^{\{\{u,ua\}\}}(u,ua)\big]^2\right]\\
 &\qquad=\sum_{a\in S}
 \mathbb E_p\left[W_s
 \big[D_{t-s}^{\{\{e,a\}\}}(e,a)\big]^2\right].
\end{align*}
We allowed terms for edges already open. The equality follows by
rerooting at $u$, so that the old root becomes $u^{-1}$. The nearest
vertex rule commutes with this change and the permutation of $Y$
preserves the norm of the difference. By \eqref{eq:proj-weight},
\eqref{eq:proj-inserted} and H\"older's inequality with exponents
$1/\delta$ and $1/(1-\delta)$, the last sum is bounded by
$C_k(1+s)^{-2k}E(t-s)^{1-\delta}$. Take the square root and use
\eqref{eq:proj-convol}.
\end{proof}

\subsection{Changes of the nearest vertex and the environment variance}

Set $F_t(\omega)=h_t^\omega(\zeta_e(\omega))$ and $m_t=\mathbb E_p F_t$.
We claim that
\begin{equation}\label{eq:proj-variance}
 \mathbb E_p\|F_t-m_t\|^2+\sum_{s\in S}\|T_s m_t-m_t\|^2
 \le C U(t)^{2(1-\delta)} .
\end{equation}
First, translation covariance and the triangle inequality give
\[
 \|T_s m_t-m_t\|
 \le \mathbb E_p\|h_t^\omega(\zeta_s)-h_t^\omega(\zeta_e)\|
 \le C U(t).
\]
For the last inequality, split over the events
$\{\zeta_s=w,\zeta_e=v\}$. Apply Cauchy--Schwarz to the indicator of each
event and use Lemma~\ref{lem:proj-fixed} for the other factor. Group pairs
by the value of $\max(d_G(e,v),d_G(s,w))$. The tail in
\eqref{eq:proj-hole} absorbs both the exponential number of pairs and
the exponential cost in Lemma~\ref{lem:proj-fixed}. Since $U(t)$ is
bounded, this proves the assertion about the second term
of \eqref{eq:proj-variance}.

For the variance, independence gives the Efron--Stein inequality
\begin{equation}\label{eq:proj-es}
 \mathbb E_p\|F_t-m_t\|^2
 \le p\sum_{j\in E(G)}
 \mathbb E_p\|F_t(\omega)-F_t(\omega^{\{j\}})\|^2 .
\end{equation}
Indeed the $j$-term including the factor $p$ is the expected conditional
variance given all edges except $j$. To verify the inequality in this
setting, enumerate the edges and decompose $F_t-m_t$ into orthogonal
martingale differences as successive edges are revealed.
The difference for edge $j$ is the conditional expectation, given the
edges revealed through $j$, of $F_t$ minus its conditional mean given
all other edges. This follows by independence. Conditional Jensen and
$L^2$ martingale convergence prove \eqref{eq:proj-es}.

At $p=1$ the variance is zero. Suppose $p<1$. Insert the intermediate
term $h_t^{\omega^{\{j\}}}(\zeta_e(\omega))$ in each difference on the
right of \eqref{eq:proj-es}. Lemma~\ref{lem:proj-onesite} handles the
part with fixed original vertex. For the other part change variables
from a closed edge to its open version. This gives
\begin{align}
 &\sum_{j\in E(G)}
 \mathbb E_p\left\|h_t^{\omega^{\{j\}}}(\zeta_e(\omega))-
 h_t^{\omega^{\{j\}}}(\zeta_e(\omega^{\{j\}}))\right\|^2\notag\\
 &\qquad=\frac{1-p}{p}\sum_{v\ne w}\mathbb E_p\left[
 N_{v,w}\|h_t^\omega(v)-h_t^\omega(w)\|^2\right].
 \label{eq:proj-change}
\end{align}
Here $N_{v,w}$ counts open edges $j$ such that $\zeta_e(\omega)=w$
and $\zeta_e(\omega\setminus\{j\})=v$. On $N_{v,w}>0$ both $I_v$
and $I_w$ equal one. Moreover, closing the edge must make the cluster
of $w$ finite, because deletion can only remove infinite-cluster
vertices and the ordering for ties is fixed.

For $I_w=1$ let $N_w$ count all open edges whose deletion makes
$C_w$ finite, and set $N_w=0$ otherwise. For $n\ge1$,
\begin{equation}\label{eq:proj-bridges}
 \mathbb P_p(N_w\ge n)
 \le \frac{pd}{1-p}\,
 \mathbb E_p[|C_w|\mathbf1_{\{n\le |C_w|<\infty\}}].
\end{equation}
Each edge counted by $N_w$ is traversed by every infinite simple path
from $w$. If $N_w\ge n$, take such a path and delete the $n$-th counted
edge in its order along the path. The resulting finite cluster of $w$
contains at least $n$ vertices. Sum over all edges that could be deleted,
changing from an open to a closed edge in the product measure. In the
resulting configuration each candidate is incident to the finite
cluster, so there are at most $d|C_w|$ possibilities. This proves
\eqref{eq:proj-bridges}. Quantities restricted to finite clusters are
understood to vanish on infinite ones. By \eqref{eq:proj-hole} all
finite moments of $N_w$ are uniformly bounded.

Keeping track of the vertex selected after deletion gives in the same way
\[
 \mathbb E_p N_{v,w}
 \le\frac{pd}{1-p}
 \mathbb E_p[|C_w|\mathbf1_{\{\zeta_e=v,\ |C_w|<\infty\}}]
 \le C\,\mathbb P_p(\zeta_e=v)^{1/2}.
\]
Since $N_{v,w}\le N_w$, interpolation between this first moment and
any sufficiently high moment shows that $\|N_{v,w}\|_{L^q}$ decreases
faster than every exponential in $d_G(e,v)$ for each fixed finite
$q\ge1$, uniformly in $w$. It vanishes unless $d_G(e,w)\le d_G(e,v)$.

In \eqref{eq:proj-change} we can multiply the norm of the difference
by $I_v I_w$. Use H\"older's inequality with exponents $1/\delta$ and
$1/(1-\delta)$, Lemma~\ref{lem:proj-fixed} and the bound by two for
the norm. The summand is at most
\[
 C\|N_{v,w}\|_{L^{1/\delta}}
 e^{C d_G(v,w)} U(t)^{2(1-\delta)} .
\]
Summing by $d_G(e,v)$ is legitimate by the preceding moment estimates
and the exponential bound on ball volumes. This proves
\eqref{eq:proj-variance}.

\subsection{Nash iteration on the coset space}

For all $f\in\ell^1(Y)$ with $\|f\|_1\le1$ we have
\begin{equation}\label{eq:proj-nash}
 \|f\|^2\le C\left(\sum_{s\in S}\|T_s f-f\|^2\right)^{r/(r+2)}.
\end{equation}
Indeed, $Y$ splits into finitely many layers $a^{-1}H/K$,
$a\in\mathcal T$. Identify a layer with $\mathbb Z^r$ by
$a^{-1}hK\mapsto\pi(h)$. For each standard basis vector $e_i$ take a
fixed lift $b_i\in H$ with $\pi(b_i)=e_i$. The unit translation in
direction $i$ on layer $a$ is realized by $a^{-1}b_i a$. Write it as
a fixed word in $S$. Telescoping along the word, using that all prefixes
act isometrically on $\ell^2(Y)$, bounds the squared difference on that
layer by a constant times the sum in \eqref{eq:proj-nash}.
If $D$ denotes the sum of the squared coordinate differences on a
single layer, Parseval's identity gives for $0<R\le1$
\[
 \|f_{\mathrm{layer}}\|_2^2\le C_r(R^r+R^{-2}D).
\]
On frequencies of norm at most $R$ use the $\ell^1$ bound, and on the
rest of $[-\pi,\pi]^r$ use
$2\sum_i(1-\cos\xi_i)\ge cR^2$. Take $R=D^{1/(r+2)}$ for $0<D\le1$,
use the trivial estimate for $D>1$, and let $R\downarrow0$ for $D=0$.
Summation over the layers proves \eqref{eq:proj-nash}.

On $I_e=1$ we have $F_t=h_t^\omega(e)$, and $\|m_t\|_1=1$. Thus
\eqref{eq:proj-variance} and \eqref{eq:proj-nash} yield
\begin{align*}
 A(t)&\le\mathbb E_p\|F_t\|^2
 =\|m_t\|^2+\mathbb E_p\|F_t-m_t\|^2\\
 &\le C\left[(A(t/4)/t)^\beta+t^{-2M(1-\delta)r/(r+2)}\right],
 \qquad \beta=(1-\delta)^2\frac r{r+2}.
\end{align*}
Choose $M$ so the exponent in the second term exceeds $r/2$.
Starting with the bound $A\le1$, each estimate
$A(t)\le C(1+t)^{-\alpha}$ gives the next exponent
$\beta(1+\alpha)$, up to any value below $\beta/(1-\beta)$.
The latter tends to $r/2$ as $\delta\downarrow0$. Choosing $\delta$
and then iterating finitely many times gives
\begin{equation}\label{eq:proj-poisson}
 A(t)\le C_\epsilon(1+t)^{-r/2+\epsilon}.
\end{equation}

\subsection{Discrete times and the coset coordinate tail}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:projection}]
Write $u_y=I_e\delta_y$. For $y,z\in Y$,
\[
 \langle u_z,\mathcal P^j u_y\rangle_{\mathcal H}
 =\mathbb E_p[I_e P_e^\omega(Z_j y=z)]\ge0 .
\]
The even-time values
$b_{2j}(y)=\langle u_y,\mathcal P^{2j}u_y\rangle_{\mathcal H}
=\|\mathcal P^j u_y\|_{\mathcal H}^2$ are nonincreasing.
A Poisson random variable of mean $n$ is even with probability
$(1+e^{-2n})/2$ and exceeds $2n$ with probability tending to zero.
For large $n$ at least $1/4$ of its mass is on even times at most $2n$.
Taking $y_0=y$ gives
\[
 b_{2n}(y)\le4\langle u_y,e^{-n(I-\mathcal P)}u_y\rangle_{\mathcal H}
 =4A(n/2).
\]
Use \eqref{eq:proj-poisson} and split the time into two nearly equal
parts. Self-adjointness and Cauchy--Schwarz give
\[
 \langle u_z,\mathcal P^n u_y\rangle_{\mathcal H}
 \le\sqrt{b_{2\lfloor n/2\rfloor}(y)b_{2\lceil n/2\rceil}(z)}
 \le C_\epsilon(1+n)^{-r/2+\epsilon}.
\]
For each $a\in\mathcal T$ choose $y=a^{-1}K$ and $z=hK$, where
$h\in H$ has $\pi(h)=b$. The event $Z_n y=z$ is exactly
$\{Z_n\in Ha,\ q(Z_n)=b\}$. Summing over the finite set of $a$ proves
\eqref{eq:proj-point}.

For \eqref{eq:proj-tail} start an auxiliary right coset $Ha_0$ uniformly
on $H\backslash\Gamma$, independently of the environment and proposals.
On an open step $s$ change the state $(\omega,Ha)$ to
$(\tau_s\omega,Hb)$, where $Has=Hb$ and $a,b\in\mathcal T$, and record
the increment $\pi(asb^{-1})$. On a hold the state is unchanged and the
increment is zero. In the product initial law the process is stationary
and reversible with the sign of the increment reversed. Indeed
$(\omega,a,s)\mapsto(\tau_s\omega,b,s^{-1})$ preserves the open-step
weight and $bs^{-1}a^{-1}=(asb^{-1})^{-1}$. The increments are uniformly
bounded. Conditional on $a_0=e$, writing $Z_i=h_i a_i$ gives
$h_{i+1}=h_i a_i s a_{i+1}^{-1}$ on open steps, so the sum of recorded
increments is exactly $q(Z_n)$.

For one coordinate let $\xi_i$ be the increment from state $V_i$ to
$V_{i+1}$ and let $b(V_i)$ be its conditional mean given $V_i$.
In the stationary law, the two sums
\[
 M=\sum_{i=0}^{n-1}(\xi_i-b(V_i)),\qquad
 \widehat M=\sum_{i=0}^{n-1}(-\xi_i-b(V_{i+1}))
\]
are sums of bounded martingale differences in the forward and reverse
directions, respectively. Their difference equals
$2\sum_i\xi_i-b(V_0)+b(V_n)$. Apply Azuma's inequality to both and
sum over the coordinates. Conditioning on $a_0=e$ costs at most
$[\Gamma:H]$, proving \eqref{eq:proj-tail} after adjusting the constants
for the bounded endpoint terms.

Finally let $R=\sqrt n\log(n+2)$. The contribution of
$\|w\|_\infty>R$ in \eqref{eq:proj-sum} at time $n$ is rapidly decreasing
by \eqref{eq:proj-tail}. The remaining terms have sum at most
\[
 C_\epsilon (1+n)^{-3/2+\epsilon}\log(n+2)^{r-3}
\]
by \eqref{eq:proj-point}, which is summable for $0<\epsilon<1/2$.
Further restriction of the terminal event only decreases each
probability. Additional independent holding of probability $1/2$ amounts
to mixing over a $\operatorname{Bin}(n,1/2)$ number of delayed steps.
The probability of fewer than $n/4$ such steps is exponentially small,
so \eqref{eq:proj-point} is preserved. The bound \eqref{eq:proj-tail}
is preserved since there are at most $n$ steps. The same summation
then gives \eqref{eq:proj-sum}.
\end{proof}

\section{Sparse switches on the infinite cluster}\label{sec:switches}

A short word can record a bit in an abelian section of the group. On a
percolation cluster, changing that bit translates the rest of the path,
so even a distant edge test can rule out the change. We first show that
a positive proportion of blocks admit both choices with comparable
probabilities. We then bound how many choices can give the same endpoint.
For this second step we retain a sparse random set of blocks and use
the projection estimate to control interactions between them.

\subsection{The algebraic hypotheses and a summable projection bound}

Let $H\leq\Gamma$ have finite index. Suppose $V\leq U$ are normal in $H$
and $M=U/V$ is abelian. Let $\pi:H\to D$ be a surjection onto a finitely
generated abelian group of rank $r\geq3$, written additively, with
$U\leq\ker\pi$. Fix $b\in U$. Suppose that $D$ acts by automorphisms
on an abelian group $A$ and that for some $a_0\in A$ the assignment
\[
 hbh^{-1}V\longmapsto a_{\pi(h)},\qquad
 a_z=z\cdot a_0\quad(z\in D),
\]
extends to a homomorphism $\varphi$ from the subgroup of $M$ generated
by these conjugates to $A$.

\begin{theorem}\label{thm:switches}
In this setting assume either of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ has prime exponent $\ell$, and for some subgroup
$L\cong\mathbb Z^3$ of $D$ the elements $(a_z)_{z\in L}$ are linearly
independent over $\mathbb F_\ell$.
\item For each integer $k\geq2$ there is a subgroup
$L=L_k\cong\mathbb Z^3$ of $D$ on which the map
\[
 (c_z)_{z\in L}\longmapsto\sum_{z\in L}c_z a_z
\]
is injective on finitely supported functions with values in
$\{0,\ldots,k-1\}$.
\end{enumerate}
For every finite symmetric generating set $S$ as above and each fixed
$p\in[0,1]$, almost surely every infinite Bernoulli bond cluster in
$G=\operatorname{Cay}(\Gamma,S)$ has strictly positive intrinsic speed
for ordinary simple random walk from every starting vertex.
\end{theorem}

In case (i) use $k=\ell$. In both cases the digit sums on the chosen
lattice are distinct. In particular $G$ has exponential growth. Indeed,
fix one such lattice and take a spanning tree of the box
$\{0,\ldots,q-1\}^3$ in a basis of $L$. A tour starting at zero and
traversing each tree edge twice lifts to a word in $H$ by fixed lifts
of the signed basis vectors. At the first visit to each site insert
either $b$ or the identity. Multiplying each resulting product on the
right by the inverse of the unmodified product leaves the ordered
product of the insertions conjugated by the corresponding unmodified
prefixes. Passing to $M$ and applying $\varphi$ gives all $2^{q^3}$
distinct binary sums. The original endpoints thus lie at $S$-distance
at most $Cq^3$ and are distinct. The bounded ratio of consecutive
values of $q^3$ gives exponential growth at all large radii.

Fix $p>p_c(G)$ and put $d=|S|$. Start at the identity $e$. At each
tick the lazy delayed walk $X$ makes a voluntary hold with probability
$1/2$ and proposes each $s\in S$ with probability $1/(2d)$. A proposal
moves the walk from $x$ to $xs$ if the edge is open and otherwise leaves
it at $x$. Write $\Pr$ for the annealed law, including any independent
randomization specified below. Set
\[
 I=\{|C_e|=\infty\},\qquad
 u_n(z)=\Pr(I,\ X_n\in H,\ \pi(X_n)=z).
\]
For every fixed lattice $L$ as above we have
\begin{equation}\label{eq:sw-summable}
 \sum_{n\geq1} s_n(L)<\infty,\qquad
 s_n(L)=\sum_{W\in D/L}\sup_{z\in W}u_n(z).
\end{equation}

To see this, compose $\pi$ with the projection onto
$D/\operatorname{Tor}(D)\cong\mathbb Z^r$ and apply
Theorem~\ref{thm:projection} to the delayed walk $Z$, restricting the
endpoint to $H$. Write $|z|$ for a word norm on $D$ and $\bar z$ for
the free image of $z$. Since the torsion subgroup is finite,
$|z|\leq C(1+\|\bar z\|_\infty)$. The extra voluntary holds amount to
running $Z$ for an independent $\operatorname{Bin}(n,1/2)$ number of
ticks. The probability of fewer than $n/4$ ticks is exponentially small.
At times between $n/4$ and $n$ the point estimate with exponent loss
$1/8$ is uniform up to a constant. The projection tail estimate at
any fixed positive multiple of $\sqrt n\log(n+2)$ is also uniform
over these times. Hence for $R_n=\sqrt n\log(n+2)$ we have
\[
 \sup_z u_n(z)\leq C n^{-r/2+1/8},\qquad
 \sum_{|z|>R_n}u_n(z)\leq C_M n^{-M}\quad(M>0).
\]
The quotient $D/L$ has rank $r-3$, so at most $C_L(1+R_n)^{r-3}$
of its cosets meet this ball. Their contribution to $s_n(L)$ is
$O_L(n^{-11/8}\log(n+2)^{r-3})$. The remaining contribution is
bounded by the tail, proving \eqref{eq:sw-summable}. We need no
uniformity in $L$.

\subsection{Two-sided records}

Each tick records either a voluntary hold, a successful proposal with
its generator, or a failed proposal with its generator. For a finite
record starting at a fixed vertex let $O$ and $F$ be the sets of
distinct unoriented edges tested open and closed, respectively. If
$O\cap F=\varnothing$, the record has probability
\begin{equation}\label{eq:sw-record}
 w\,p^{|O|}(1-p)^{|F|},
\end{equation}
where $w$ is the product of the probabilities of the proposals and
voluntary holds. A conflict gives probability zero. At $p=1$ we omit
failures and the closed-edge factor throughout.

At a deterministic cut, translate the current vertex to $e$ and read
the past backwards. Reverse a successful proposal by inverting its
generator, keep the generator of a failed proposal, and leave voluntary
holds unchanged. The past and future now have the law of two walks
from $e$ in the same environment, independent given that environment.
Indeed, reversal preserves the proposal weights and translation
preserves the edge constraints in \eqref{eq:sw-record}. The same
change of variables preserves $I$, since the root moves inside its
cluster. Equivalently one can start two infinite halves in this way.
The resulting two-sided law is invariant under recentering at any
deterministic tick.

\begin{lemma}\label{lem:sw-occupation}
For the quenched occupation function
$G_\omega(e,x)=\sum_{n\geq0}\Pr^\omega_e(X_n=x)$,
\[
 \mathbb E\!\left[\mathbf1_I\sum_x G_\omega(e,x)^2\right]<\infty.
\]
\end{lemma}

\begin{proof}
On $I$ there is a random $\kappa>0$, with all inverse moments finite
on $I$, such that every finite connected $W\subset C_e$ containing $e$
has at least $\kappa |W|^{5/6}$ open boundary edges. We recall why the
anchored estimate of \cite[Theorem~1]{DLRSV} gives this form. For
$|W|=s$, a ball about $e$ of radius $O(\log(2s))$ contains at least
$2s$ elements. Averaging over these elements gives a $g$ with
$wg\notin W$ for at least $s/2$ vertices $w\in W$, since at most $s^2$
pairs $(w,g)$ have $w,wg\in W$. Following a fixed shortest word for
$g$ from these vertices, the first exits at any one step use distinct
edges. Thus the ambient edge isoperimetric profile at size at least $n$
is bounded below by $c n^{5/6}$. The cited theorem, applicable to this
transitive locally finite graph and supercritical independent bond law,
bounds the probability on $I$ of failure of the corresponding anchored
bound at size $n$ by $C\exp(-c n^{5/6})$. Summing over sizes gives a
threshold with stretched exponential tail. Smaller sets have at least
one open boundary edge, yielding the stated $\kappa$.

In a finite connected domain of $C_e$ containing $e$, let $g$ solve
the Dirichlet problem for the unnormalized open Laplacian with source
$\delta_e$ and zero exterior values. Denote the associated bilinear
energy by $\mathcal E$, summing products of differences over unoriented
open edges, and write $\mathcal E(v)=\mathcal E(v,v)$. By the maximum
principle $g\geq0$, and each nonempty positive superlevel set is
connected and contains $e$. Indeed a component missing $e$ would have
a positive maximum propagating by harmonicity to its boundary.
For $v=\min(g,a)$ with $a>0$, layer integration, Minkowski's inequality
in $\ell^{6/5}$, and coarea give
\[
 \|v\|_3^{5/2}
 \leq \kappa^{-1}\sum_{\{x,y\}\in\omega}
       |v(x)^{5/2}-v(y)^{5/2}|
 \leq C_d\kappa^{-1}\|v\|_3^{3/2}\mathcal E(v)^{1/2}.
\]
The last step uses the derivative of $t^{5/2}$ and Cauchy--Schwarz.
Truncation gives $\mathcal E(v)\leq\mathcal E(g,v)=v(e)\leq a$.
Consequently
\[
 |\{g\geq a\}|\leq a^{-3}\|v\|_3^3
       \leq C_d\kappa^{-3}a^{-3/2}.
\]
Taking $a=g(e)=\|g\|_\infty$ gives $\|g\|_\infty\leq C_d\kappa^{-2}$.
Integration against $2a\,da$ up to this bound gives
$\sum_x g(x)^2\leq C_d\kappa^{-4}$. The killed occupation function
equals $2d\,g$, since the lazy delayed transition operator is the
identity minus the open Laplacian divided by $2d$. Exhaustion and
monotone convergence prove the claim.
\end{proof}

On $I$ only finitely many pairs of times on opposite halves have
vertices at ambient distance at most two, almost surely. Indeed the
conditional expected count is bounded by $|B_G(e,2)|\sum_x G_\omega(e,x)^2$
by Cauchy--Schwarz for each right translation of length at most two.
The same assertion holds for two walks in independent environments
on their respective infinite clusters, even if one path is translated
on the left by any fixed element. In that case use the function
$x\mapsto\mathbb E[\mathbf1_I G_\omega(e,x)]$, which belongs to
$\ell^2$ by Jensen's inequality and Lemma~\ref{lem:sw-occupation}.
Each half on $I$ also visits every fixed finite set only finitely often.

Let $\mathsf M$ be the law of the two half-records in the common
environment and $\mathsf R$ the product of the two unconditioned
one-sided laws. Let $J$ count distinct edges tested by both halves
and $B$ be the event that both paths are unbounded. Under either law,
$B$ agrees almost surely with both root clusters being infinite.
For $K\geq1$ we have the measure inequality
\begin{equation}\label{eq:sw-domination}
 \left.\mathsf M\right|_{\{J\leq K\}\cap B}
 \ \leq\ c_p^K\left.\mathsf R\right|_B,\qquad
 c_p=\max\{p^{-1},(1-p)^{-1}\}\quad(p<1),\qquad c_1=1 .
\end{equation}
Indeed, for a pair of finite prefixes with at most $K$ shared edges,
each compatible shared test contributes a factor $p^{-1}$ or
$(1-p)^{-1}$ to the ratio of the common-environment probability to
the product probability, counted once per edge. Incompatible prefixes
have zero common-environment probability. Prefixes already sharing
more than $K$ edges give zero on the restricted left side. This
proves the bound on the cylinder algebra before restricting to $B$.
Extend by a monotone class argument and then restrict both sides to
$B$. The right-hand measure thus uses two independent, unnormalized
restrictions to infinite clusters.

\subsection{Uncertainty of the selected digits}

Fix a word $s_1\cdots s_m=b$ of length $m\geq1$. The zero pattern
consists of $m$ voluntary holds. The one pattern consists of successful
proposals of $s_1,\ldots,s_m$ in order. Independently of the walk, mark
each of $N$ successive blocks of length $m$ with probability
$\delta\in(0,1)$, independently across blocks. Index the blocks by
$0\leq i<N$. Select block $i$ if it is marked, $X_{im}\in H$, and its
record is one of these two patterns.

Let $R$ contain the marks, the selected indices and every nonselected
record. Let $T$ list the selected binary digits, padded by a dummy
symbol at each nonselected index. In a formal record we compute
positions using the recorded successes even if the edge constraints
are inconsistent. Changing a selected digit at a prefix $h\in H$
left translates all subsequent block boundaries by $hb^{\pm1}h^{-1}$
in $U\leq\ker\pi$. This preserves membership in $H$ and the projection
where defined. Thus filling all selected blocks with zeros recovers
from $R$ all these boundary data, and changing any digit preserves
the selection rule. In particular the event
\[
 E_N=\{\text{some }0\leq i\leq N\text{ has }X_{im}\in H
                   \text{ and }|\pi(X_{im})|>D_0\}
\]
is $R$-measurable for every fixed $D_0>0$. It also depends only on the
actual walk, independently of the marks. Write $\mathsf H$ for Shannon
entropy with natural logarithms.

\begin{lemma}\label{lem:sw-bits}
There is a constant $c_*>0$ independent of $\delta,D_0,k,L$ such that
\begin{equation}\label{eq:sw-bits}
 \liminf_{N\to\infty}\frac{\Pr(E_N)}{N}
       \mathsf H(T\mid R,E_N=1)\ \geq\ c_*\delta .
\end{equation}
\end{lemma}

\begin{proof}
We first construct an event of positive probability for the two-sided
process centered at a block start. We require the zero pattern in that
block and leave the past and the subsequent future records fixed when
testing the one pattern.

Start with two independent half-records restricted to unbounded paths,
using the measure $\mathsf R|_B$ of positive mass. Read the first half
as a reversed past from $e$. Append the second half after the block,
starting at $e$ or $b$ according to the proposed pattern. In both
placements there are almost surely only finitely many pairs of tests
of a common edge by the two halves. Also each half tests edges of the
fixed word only finitely often. These facts follow from the occupation
bounds above. Within each half all tests are consistent. Thus for some
fixed integer $L_0$, on a set of positive measure both placements
share at most $L_0$ distinct edges between the halves and every failure
conflicting with any success in either placement occurs in the first
$L_0$ ticks of its half. Here the successes include those of the
inserted word. Replace all failures in these two initial windows by
voluntary holds. This preserves the paths, removes every conflict
and creates none.

Insert the zero pattern between the modified halves. The image of the
restricted measure just constructed is dominated by a constant times
the true centered two-sided law. To check this on prefixes of each
half of length at least $L_0$, replacing failures by holds can only
increase the single-half probability in \eqref{eq:sw-record}. Each
modified pair has at most $(1+d)^{2L_0}$ preimages among prefix pairs.
For a compatible modified pair the true probability with the zero
pattern is at least $2^{-m}$ times the product of the modified
single-half probabilities, since common edge constraints are paid for
only once. This gives domination on cylinders and hence on the full
record space. In particular there is an event $\mathcal A$ of positive
probability under the true law on which the zero pattern occurs, both
halves are unbounded, both placements are consistent, and the two
shared-edge counts are at most $L_0$.

For every finite segment containing this block on $\mathcal A$, fix
all records outside the block. The ratio of the one-pattern probability
to the zero-pattern probability is
\[
 d^{-m} p^\alpha(1-p)^\beta,\qquad
 -L_0\leq\alpha\leq m+L_0,\qquad |\beta|\leq L_0
\]
for $p<1$, and $d^{-m}$ for $p=1$. Indeed, counts within the two
halves are unchanged, the overlaps in each placement cost at most
$L_0$ edges, and the word adds at most $m$ distinct open edges.
This is a comparison of unconditioned record probabilities.

We next verify that a positive proportion of centers also satisfy
the subgroup and distance requirements. Let $Y_j$ be the vertex after
$jm$ ticks of the reversed past from $e$. Almost surely,
\[
 f=\lim_{n\to\infty}\frac1n\sum_{i=0}^{n-1}\mathbf1_{\{Y_i\in H\}}>0.
\]
Indeed, give the environment viewed from the walk an independent
uniform right coset $Hx\in H\backslash\Gamma$ and multiply the coset
on the right by each actual increment. The product law is stationary
by reversal of the environment process and the fact that every
increment permutes the cosets. Apply the pointwise ergodic theorem
at multiples of $m$ to the indicator of coset $H$. On the invariant
event where its limiting average is zero, the integral of the initial
indicator is zero as well. Conditioning the initial coset to be $H$
therefore gives the assertion. On $I$ the projections along these
returns eventually leave every fixed ball, by \eqref{eq:sw-summable}
for one fixed lattice, a finite sum over the ball, and Borel--Cantelli.

When centered at block $i$, the starting point of that block in the
original coordinates is $Y_i^{-1}$. Suppose $Y_i\in H$ and some
$0\leq j\leq i$ has $Y_j\in H$ and $|\pi(Y_j)|>2D_0$. Then either
$|\pi(Y_i^{-1})|>D_0$ or $|\pi(Y_i^{-1}Y_j)|>D_0$. Both vertices are
block boundaries, so $E_N$ holds. Call the conjunction of these tests
on the reversed past and $\mathcal A$ the event $\mathcal A_i$ in the
centered law. On $\mathcal A$ the past is unbounded and hence $I$
holds almost surely. The test involving $j$ therefore holds for all
sufficiently large $i$. Using the same centered law for each index,
Fatou's lemma gives
\[
 \liminf_{N\to\infty}\frac1N\sum_{i=0}^{N-1}\Pr(\mathcal A_i)
 \ \geq\ \mathbb E[\mathbf1_{\mathcal A}f]>0 .
\]
The right side is independent of the distance threshold and of the
choice of auxiliary digits and lattice.

Finally, on $E_N$ the entropy chain rule and conditioning give
\[
 \mathsf H(T\mid R,E_N=1)
 \geq\sum_{i=0}^{N-1}
    \mathsf H(T_i\mid R,T_{-i},E_N=1),
\]
where $T_{-i}$ omits index $i$. Whenever block $i$ is marked and the
recentered process realizes $\mathcal A_i$, it is selected. In the
corresponding fiber of $(R,T_{-i})$ both possible patterns occur with
conditional probabilities bounded below by a fixed positive constant,
by the finite-record ratio above. The marks are unchanged and $E_N$
is fixed by $R$. In particular we use $\mathcal A_i$ only to identify
such fibers and do not condition the digit law on $\mathcal A_i$ or
on $I$. Their total probability for this index is at least
$\delta\Pr(\mathcal A_i)$ by independence of the mark. The uniform
positive lower bound on binary entropy in these fibers proves
\eqref{eq:sw-bits}.
\end{proof}

\subsection{Auxiliary digits and the largest binary fiber}

For a finite multiset $C$ of sites in $D$, use independent uniform
digits $B_j\in\{0,\ldots,k-1\}$, one per occurrence $x_j$ in $C$.
Define
\[
 F(C)=\mathsf H\Big(\sum_j B_j a_{x_j}\Big),\qquad
 M(C)=\max_{y\in A}
 \#\Big\{t\in\{0,1\}^{|C|}\ \Big|\ \sum_j t_j a_{x_j}=y\Big\}.
\]
The auxiliary digits are used only in $F$. The bound below applies
regardless of the joint distribution of the actual binary digits.

\begin{lemma}\label{lem:sw-fiber}
With $\eta_k=0$ in case \textup{(i)} and $\eta_k=2\log(2)/k$ in
case \textup{(ii)}, one has
\begin{equation}\label{eq:sw-fiber}
 \log M(C)\leq |C|\log k-F(C)+\eta_k|C|.
\end{equation}
\end{lemma}

\begin{proof}
Fix a largest binary fiber. Given a sample of the uniform digits,
freeze the indices where the sample equals $0$ or $k-1$. If their
number is $q$, a subfamily of size at least $2^{-q}M(C)$ has fixed
bits on these indices. Subtract one member of that subfamily from
each member and add the resulting distinct difference vectors to the
sample. They vanish at the frozen indices, and elsewhere each entry
has absolute value at most one. The new arrays stay in range and have
the same sum as the sample. In case (i) use the whole family without
freezing and perform addition modulo $\ell$, which preserves sums
because $\ell A=0$ and preserves distinctness because the original
binary arrays are distinct modulo $\ell$. For a uniform sample the
expected log size of its fiber is the conditional entropy of the
array given its sum, namely $|C|\log k-F(C)$. Taking expectations
and using $\mathbb E q=2|C|/k$ in case (ii) proves the bound.
\end{proof}

We develop the ordered-box argument of \cite[Sections~3--4]{Nilsson}
in the form needed here. Write $\sqcup$ for multiset union and
$t+C$ for translation. The marginal entropy
\[
 \Delta_u(C)=F(C\sqcup\{u\})-F(C)
\]
is the mutual information of the new digit with the resulting sum.
It lies in $[0,\log k]$ and decreases weakly upon adding independent
terms, by data processing. Translation preserves $F$ because the
action on $A$ is by automorphisms.

Take a cubic box $B_0$ in a fixed basis of $L$, with an arbitrary total
order, and let $B_{<u}$ be the prefix strictly before $u$. Put
\[
 g(C)=\frac1{|B_0|}\sum_{u\in B_0}
       \Delta_u\big((u+C)\sqcup B_{<u}\big),\qquad
 \Lambda(z,C)=g(z+C)-g\big((z+C)\sqcup\{z\}\big).
\]
Digit uniqueness on $L$ gives $g(\varnothing)=\log k$. Translation
and decreasing marginals give $g(C)\leq\Delta_0(C)$ and
$0\leq\Lambda(z,C)\leq\log k$. For any finite set $W$ in a single
coset of $L$,
\begin{equation}\label{eq:sw-box}
 \sum_{z\in W}\Lambda(z,C)
 \leq \frac{|B_0+W|}{|B_0|}\log k.
\end{equation}
Indeed, group the summands in the double sum by $t=u+z$. For a fixed
$t$, put $D_u=(t+C)\sqcup B_{<u}$. The difference in the summand is
\[
 \Delta_u(D_u)-\Delta_u(D_u\sqcup\{t\})
   =\Delta_t(D_u)-\Delta_t(D_u\sqcup\{u\}).
\]
Extend this nonnegative sum to all $u\in B_0$. It telescopes to
$\Delta_t(t+C)-\Delta_t((t+C)\sqcup B_0)\leq\log k$.
This proves \eqref{eq:sw-box}. For each fixed horizon $N$ we may take
the side length so large that the ratio there is at most two for
every subset of possible site differences in one coset. Indeed there
are only finitely many differences at that horizon, including all
projections of elements of $H$ of word length at most $2Nm$. After
translation into $L$, each nonempty finite set increases the side
length of a containing box by at most a fixed additive constant.

For a chronologically ordered list $C=(x_i)$, let $A_i$ consist of
the later sites relative to $x_i$, with multiplicity. Adding sites in
reverse order gives
\begin{align}
 |C|\log k-F(C)
 &=\sum_i\big(\log k-\Delta_0(A_i)\big) \notag\\
 &\leq\sum_i\big(\log k-g(A_i)\big)
   =\sum_{i<j}\Lambda(x_j-x_i,A_j).
 \label{eq:sw-pairs}
\end{align}
For the last equality, build $A_i$ in reverse order. Just before
adjoining $x_j-x_i$, the multiset already present is
$(x_j-x_i)+A_j$, so the loss in $g$ is exactly the indicated term.

\subsection{Pruning and recovery from the endpoint}

Let $C$ now be the list of selected sites $x_i=\pi(X_{im})$ in
chronological order, keeping the original block indices. We bound
the deficit $|C|\log k-F(C)$ on $I$ by temporarily deleting sites
where the past and future have too much overlap.

Use the common two-sided extension of the record, including the
parts outside the observation window. Index a tick by its starting
time. For an integer $K\geq1$ call the cut at $jm$ good if no edge
tested before $jm$ is tested at or after $jm+K$. By the finiteness
of the number of close pairs of times and stationarity under
recentering,
\[
 \epsilon(K)=\Pr(I,\ \text{the cut at }jm\text{ is bad})
      \longrightarrow0\qquad(K\to\infty)
\]
independently of $j,N$. At a good cut at most $K$ distinct edges
are tested on both sides. Moreover, if the cut at $jm$ is good,
the goodness of every later cut at $hm$ can be determined from
the future starting at $jm$. Indeed, tests at or after $hm+K$
cannot coincide with tests before $jm$. It suffices to compare
them with the tests in $[jm,hm)$.

Let $C'$ retain only the selected sites at good cuts. This deletion
is used for a samplewise inequality and need not be determined by
$R$. As $F$ is nondecreasing, each deletion costs at most $\log k$
in bounding the original deficit by the new one. The expected cost
on $I$ is at most $N\delta\epsilon(K)\log k$, since deletion requires
a mark and the marks are independent of the two-sided record.

Consider the contribution from a fixed pair of indices $i<j$ in
\eqref{eq:sw-pairs} for $C'$, understood to be zero if either index
is absent. On the event that both occur, $X_{jm}\in H$ and the
cut there is good. In coordinates centered at this cut define
\[
 Y=X_{jm}^{-1}X_{im},\qquad
 V_h=X_{jm}^{-1}X_{hm}\quad(j<h<N).
\]
Then $Y\in H$ and $x_j-x_i=-\pi(Y)$. For later indices use the
following rule, defined on every future record. Keep $h$ when it
is marked, its block realizes a pattern, $V_h\in H$, and no test
in $[jm,hm)$ recurs at or after $hm+K$. Form the multiset
$\widetilde A_j$ of $\pi(V_h)$ for those indices. On the event
under consideration this is precisely $A_j$ for $C'$, by the
preceding observation about good cuts. It uses only the record from
$jm$ onward and the marks with indices $h>j$.

We can now discard the pattern tests at $i,j$, goodness at $i$,
and the absolute subgroup test at $j$. By nonnegativity an upper
bound on $I$ is the expectation of
$\Lambda(-\pi(Y),\widetilde A_j)$ restricted to $I$, the two marks,
$Y\in H$ and goodness at $j$. The two marks supply a factor
$\delta^2$. Goodness at $j$ implies $J\leq K$ at this cut, and
$I$ agrees with $B$ up to null sets. Apply \eqref{eq:sw-domination}
to the remaining nonnegative integrand, including the independent
later marks. Under the resulting product measure the future list
is independent of the reversed past. The latter assigns mass
$u_{(j-i)m}(-z)$ to $Y\in H$, $-\pi(Y)=z$. For each fixed future
list, \eqref{eq:sw-box} on the finite support in each coset gives
\[
 \sum_{z\in D}u_{(j-i)m}(-z)\Lambda(z,\widetilde A_j)
 \leq 2\log k\sum_{W\in D/L}\sup_{z\in W}u_{(j-i)m}(-z)
 =2\log k\,s_{(j-i)m}(L).
\]
Negation permutes the cosets. The future measure has mass at most
one, so the expected contribution of this pair on $I$ is at most
$2\delta^2 c_p^K\log k\,s_{(j-i)m}(L)$. Summing by the gap $j-i$
and using \eqref{eq:sw-summable} gives
\begin{equation}\label{eq:sw-deficit}
 \frac1N\mathbb E\big[\mathbf1_I(|C|\log k-F(C))\big]
 \leq\delta\epsilon(K)\log k+\delta^2 C(K,k,L),
\end{equation}
with $C(K,k,L)$ finite and independent of $N,\delta,D_0$.

On $I^c\cap E_N$ the deficit is at most $|C|\log k$. Let
\[
 \rho(D_0)=\Pr\big(|C_e|<\infty,\ 
         \exists h\in C_e\cap H\text{ with }|\pi(h)|>D_0\big).
\]
This tends to zero as $D_0\to\infty$. Since $E_N$ is independent
of the marks and $|C|$ is bounded by their number, the expected
cost here is at most $N\delta\rho(D_0)\log k$. Combining
\eqref{eq:sw-fiber} and \eqref{eq:sw-deficit}, and using
$\mathbb E|C|\leq N\delta$, yields
\begin{equation}\label{eq:sw-ambiguity}
 \frac1N\mathbb E[\mathbf1_{E_N}\log M(C)]
 \leq\delta\big[\eta_k+(\epsilon(K)+\rho(D_0))\log k\big]
          +\delta^2 C(K,k,L).
\end{equation}
In case (i) keep $k=\ell$. In case (ii) first choose $k$ with
$\eta_k<c_*/8$ and fix its lattice. Next choose $K,D_0$ so large
that $(\epsilon(K)+\rho(D_0))\log k<c_*/8$. Finally take $\delta>0$
small enough that $\delta C(K,k,L)<c_*/4$. The right side of
\eqref{eq:sw-ambiguity} is then less than $c_*\delta/2$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:switches}]
Let $P$ be the endpoint of the formal all-zero filling of $R$ and
$h_i$ the corresponding prefixes at the selected block starts. Both
are determined by $R$, and $h_i\in H$ with $\pi(h_i)=x_i$. Extracting
the insertions from the word in chronological order gives
\[
 X_{Nm}P^{-1}=\prod_{i\ \mathrm{selected}} h_i b^{T_i} h_i^{-1}\in U,
 \qquad
 \varphi\big((X_{Nm}P^{-1})V\big)
       =\sum_{i\ \mathrm{selected}}T_i a_{x_i}.
\]
Thus given $R$ and the actual endpoint, at most $M(C)$ arrays of
digits are possible. Since $E_N$ is determined by $R$, conditional
mutual information on $E_N$ yields
\begin{align*}
 \mathsf H(X_{Nm})
 &\geq\Pr(E_N)\big[\mathsf H(T\mid R,E_N=1)
                  -\mathsf H(T\mid X_{Nm},R,E_N=1)\big]\\
 &\geq\Pr(E_N)\mathsf H(T\mid R,E_N=1)
                  -\mathbb E[\mathbf1_{E_N}\log M(C)].
\end{align*}
By \eqref{eq:sw-bits} and \eqref{eq:sw-ambiguity},
\[
 \liminf_{N\to\infty}\frac{\mathsf H(X_{Nm})}{Nm}
       \geq \frac{c_*\delta}{2m}>0 .
\]
We have proved exponential growth and this annealed entropy bound
for every $p>p_c(G)$. Lemma~\ref{lem:upgrade} now gives the asserted
conclusion for ordinary simple random walk on all infinite clusters,
including the full graph at $p=1$. The critical case is covered by
the exponential-growth result of \cite[Theorem~1]{Hutchcroft} used
in that lemma, and below criticality there are almost surely no
infinite clusters.
\end{proof}

\section{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
On a nonamenable Cayley graph, \cite[Theorem~1.3]{BLS} gives positive speed on every infinite Bernoulli cluster, in particular for the full graph at $p=1$. Ambient distance is bounded above by intrinsic distance, and existence and constancy within each cluster for the intrinsic limit follow by the degree-tilt argument of Lemma~\ref{lem:upgrade}. This uses only invariance of the edge law when the mean degree is positive. If it is zero all clusters are singletons.

In the remaining cases we have $H,N$ as in Theorem~\ref{thm:algebra}, using its last assertion for an amenable linear group. Use the layers $M_i$ of that theorem. If no layer admits a high-dimensional pair, its first assertion gives alternative \textup{(i)}, including the full graph by the all-open law.

Otherwise take a high-dimensional pair $(a,\mathfrak p)$ in $M_i$. In Theorem~\ref{thm:switches} set
\[
 U=N_i,\qquad V=N_{i+1},\qquad A=(C,+),\qquad a_0=1_C .
\]
Use $b,\pi,D$ from the second assertion of Theorem~\ref{thm:algebra}. Write the group law of $D$ additively and let it act on $A$ by multiplication by the corresponding units. The subgroup generated by the conjugates of $bV$ is precisely $Ra$, so $Ra\to C$ is the required map $\varphi$. The two characteristic cases give the respective digit hypotheses. In particular the switch and projection stay fixed while the digit bound varies. Theorem~\ref{thm:switches} now gives alternative \textup{(ii)}, again including $p=1$. The test does not involve the generating set. The two alternatives are mutually exclusive by their full-graph conclusions.
\end{proof}

For example let $\Gamma=(\bigoplus_{\mathbb Z^j}\mathbb F_2)\rtimes\mathbb Z^j$ with the shift action, $j\ge1$. For $N$ the lamp subgroup the only nontrivial layer is the Laurent polynomial ring in $j$ variables over $\mathbb F_2$, as a module over $\mathbb Z[\mathbb Z^j]$. Every nonzero element has annihilator $(2)$. Hence for $j\le2$ no prime quotient can meet the dimension threshold, whereas for $j\ge3$ the prime $(2)$ itself does. This recovers the split at dimension three for every generating set and every bond parameter.

\paragraph{Scope of the formal checks.}
The accompanying Lean files prove deterministic parts of the switch argument. They cover the cut conditions for path records, the factorization and recovery of the endpoint sum, and bounds for the largest binary fiber. The probability estimates, the algebraic classification and the passage to speed are proved here on paper.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs in this paper,
wrote the manuscript and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}